\let\JZKernelLabel\label
\documentclass[aps,pra,11pt,notitlepage,tightenlines,nofootinbib,superscriptaddress]{revtex4-2}
\IfFormatAtLeastTF{2023-06-01}{\let\label\JZKernelLabel}{}
\usepackage{newpxtext,newpxmath}

\usepackage{amsthm,amssymb,amsmath,mathtools}
\usepackage[cal=boondox]{mathalfa}
\usepackage[shrink=25,stretch=20]{microtype}
\usepackage{xcolor}
\definecolor{PaperTeal}{RGB}{0,110,110}
\usepackage[backref=page,colorlinks=true,linkcolor=PaperTeal,
            citecolor=PaperTeal,urlcolor=PaperTeal]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{consequence}{Corollary}

\makeatletter
\let\auto@bib@innerbib\@empty
\def\NAT@cmprs{\z@}
\makeatother

\hypersetup{pdfencoding=auto,pdftitle={Noncomputability of quantum, private and classical capacities},
pdfauthor={Jinzhao Wang},
pdfsubject={Uniform approximation of communication rates for memoryless quantum channels}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:\nolinkurl{#1}}}}
\AddToHook{env/thebibliography/before}{\interfootnotelinepenalty=10000}

\AddToHook{env/thebibliography/begin}{\interlinepenalty=10000\relax}

\begin{document}

\title{Noncomputability of quantum, private and classical capacities}
\author{Jinzhao Wang}
\affiliation{Zyphra, San Francisco, CA 94105, USA}

\begin{abstract}
Estimating the quantum, private or classical capacity of a memoryless
quantum channel is Turing equivalent to the halting problem, even at
fixed additive accuracy on real rational Choi matrices. The three block
rates can agree to any prescribed tolerance at every length yet fall
arbitrarily far below their capacities up to any computable cutoff.
We encode permutations by Bell pairs across channel uses and recover
a matching from arbitrary entangled inputs. The resulting bounds on
minimum output entropy also rule out fixed-accuracy estimation of
the classical strong converse exponent above capacity.
\end{abstract}
\maketitle
\begingroup
\renewcommand{\baselinestretch}{0.82}\small
\tableofcontents
\endgroup

\section{The capacity problem}\label{sec:intro}

Can an algorithm estimate the classical capacity of a quantum channel
to within one bit per use? We prove that no algorithm works for all
finite-dimensional memoryless channels, even given the exact Choi
matrix with real rational entries. The same holds for quantum and
private capacity.

A quantum channel \(\mathcal N\) is a completely positive,
trace-preserving map on matrices. We work in finite dimensions with
memoryless channels, so \(n\) uses act as \(\mathcal N^{\otimes n}\).
The classical capacity \(C\) and quantum capacity \(Q\) are the
suprema of the rates at which one can transmit bits and qubits,
respectively, with vanishing error. The private capacity \(P\)
is the classical capacity under the additional requirement that
the information leaked to the full environment tend to zero.
We allow no prior entanglement, shared key or auxiliary communication.
Rates are per use. Logarithms have base two unless written \(\ln\).

Write \([n]=\{1,\ldots,n\}\), \(AB\) for a joint register and
\(A^n\) for \(n\) copies of \(A\). For a state \(\rho\) write
\(S(A)=-\operatorname{Tr}\rho_A\log\rho_A\) for the entropy of its
marginal on \(A\). Put \(S(A\mid B)=S(AB)-S(B)\) and
\(I(A:B\mid D)=S(A\mid D)-S(A\mid BD)\), omitting trivial \(D\).
We use \(H\) for classical registers, even with quantum side
information, and \(h_2\) for binary entropy.

A Stinespring isometry for \(\mathcal N^{\otimes n}\) sends the
input to the receiver \(Y\) and the environment \(Z\)
\cite{Stinespring}. Tracing out \(Z\) gives \(\mathcal N^{\otimes n}\),
and tracing out \(Y\) gives its complementary channel. For input
\(\omega\) the coherent information is
\(I_c(\omega)=S(Y)-S(Z)\). Let \(X\) label a finite ensemble
\(\{p_x,\omega_x\}\). Optimizing the coherent, private and Holevo
information per use gives
\[
 q_n=\frac1n\max_\omega I_c(\omega),\qquad
 p_n=\frac1n\sup_{\{p_x,\omega_x\}}\big[I(X:Y)-I(X:Z)\big],\qquad
 c_n=\frac1n\sup_{\{p_x,\omega_x\}} I(X:Y).
\]
Inputs may be mixed and entangled across all \(n\) uses. For an
ensemble with mean input \(\bar\omega=\sum_xp_x\omega_x\), the
private information \(I(X:Y)-I(X:Z)\) equals
\(I_c(\bar\omega)-\sum_xp_x I_c(\omega_x)\). Pure signals have zero
coherent information, so a pure decomposition achieves
\(I_c(\bar\omega)\). Hence \(q_n\le p_n\le c_n\).
Devetak \cite[Eq.~(30) and Proposition~7 of the preprint]{Devetak}
proved \(Q=\lim_n q_n\) and \(P=\lim_n p_n\). The classical coding
theorem \cite{SW,Holevo} applied to blocks and the Holevo bound
\cite{HolevoBound} on decoding give \(C=\lim_n c_n\).

Our reduction uses the minimum output entropy per use and its limit,
\[
 h_n(\mathcal N)=\frac1n\min_\omega S(\mathcal N^{\otimes n}(\omega)),
 \qquad h_\infty(\mathcal N)=\lim_n h_n(\mathcal N)=\inf_n h_n(\mathcal N).
\]
Concavity allows pure inputs in the minimum. Products of inputs
or ensembles make \(nh_n\) subadditive and \(nq_n,np_n,nc_n\)
superadditive. Thus each capacity is the supremum of its block
rates, even when those rates fluctuate.

We give the algorithm both dimensions and the unnormalized Choi
matrix \(\sum_{ij}|i\rangle\langle j|\otimes
\mathcal N(|i\rangle\langle j|)\) \cite{Choi}.
We call the matrix rational if its entries lie in \(\mathbb Q(i)\)
and real rational if they lie in \(\mathbb Q\). For rational data,
finite nets and entropy continuity \cite{Audenaert} let us compute
\(q_n,p_n,c_n,h_n\) to arbitrary accuracy at each fixed \(n\).
For either ensemble optimization it suffices to preserve the mean
input and one more real number, the mean output entropy or mean
coherent information. Carath\'eodory's theorem therefore bounds
the ensemble size by the square of the block input dimension plus one.

The allowed error may grow with dimension. We call it computable
if one algorithm approximates it to any given positive rational
tolerance at every dimension.

\begin{theorem}\label{thm:main}
Let \(d\) be the larger of the input and output dimensions, and let
\(e(d)\ge0\) be computable with \(e(d)=o(\log d)\).
For each of \(Q,P,C,h_\infty\), no algorithm given a real rational
Choi matrix always halts and returns a rational estimate with
additive error at most \(e(d)\).

For each of \(Q,P,C\) the same conclusion holds for
\(e(d)=o(\sqrt{\log d})\) even under the promise
\(c_n-q_n\le\delta\) for every \(n\), for any fixed rational \(\delta>0\).
\end{theorem}

How much information would an estimator supply? A halting oracle
decides whether a given program halts. An estimation oracle returns
any rational within the requested tolerance. We allow adaptive
queries and require the reduction to work for every valid sequence
of answers.

\begin{consequence}[Turing degree]
On real rational channels, uniform approximation of each of
\(Q,P,C,h_\infty\) has Turing degree \(\mathbf 0'\), the degree
of the halting problem. A halting oracle gives arbitrary accuracy.
In the other direction any fixed positive rational accuracy suffices.
For the three capacities the reduction to estimation can use only
channels satisfying the promise of Theorem~\ref{thm:main}.
\end{consequence}

\begin{proof}
For \(F=Q,P,C\) let \(f_n=q_n,p_n,c_n\), respectively. For rational
\(r\) the comparisons
\[
 F>r\ \Longleftrightarrow\ \exists n\; f_n>r,\qquad
 h_\infty<r\ \Longleftrightarrow\ \exists n\; h_n<r
\]
can be recognized by searching over blocklengths and precisions
in parallel. A strict inequality at a finite length is eventually
certified by a sufficiently accurate estimate. A halting oracle
decides whether each search succeeds.
Bisection in \([0,\lceil\log d\rceil]\) then gives the requested
precision, including when a midpoint equals the limit.

Conversely, the search in Sec.~\ref{sec:halting} with an estimator for
\(h_\infty\) halts exactly on nonhalting machines. Run it in parallel
with the machine itself. For a capacity oracle, first use
Sec.~\ref{sec:effective} to supply the entropy estimates. That
construction enforces the promise at every queried channel.
\end{proof}

The strict threshold sets \(\{(\mathcal N,r):F(\mathcal N)>r\}\)
and \(\{(\mathcal N,r):h_\infty(\mathcal N)<r\}\) are therefore
computably enumerable, meaning that a program can list all their
members and no others. Each has degree \(\mathbf 0'\) by the same
bisection argument. For \(Q\) and \(P\) even the threshold can be
fixed in advance. For each rational \(r\ge0\), the problems \(Q>r\)
and \(P>r\) are each complete for the computably enumerable sets
under many-one reductions \cite[Theorem~6]{WangPositive}. A single
computable transformation of the input thus reduces the halting
problem to either test.

Even if the three block rates agree to within \(\delta\) at every
length, a computable cutoff based on the entire channel matrix
can stop too early for all three capacities at once.

\begin{consequence}[Blocklength]
Fix rational \(\delta>0\) and \(K>0\). Let an algorithm return a
positive integer \(L(\mathcal N)\) on every real rational channel
satisfying the promise in Theorem~\ref{thm:main}. For some such
channel,
\[
 Q-\max_{1\le j\le L(\mathcal N)}c_j>K .
\]
Thus every one of the three rates falls short of its own capacity
by more than \(K\) throughout this range.
\end{consequence}

\begin{proof}
Otherwise the displayed maximum would lie between \(Q-K\) and
\(C\le Q+\delta\) on every promised input. Evaluating this finite
maximum to within one bit would contradict Theorem~\ref{thm:main}.
\end{proof}

Cubitt et al.~\cite{CEMOPS} constructed, for any prescribed \(n\),
a channel with \(q_n=0<Q\). Elkouss and Strelchuk
\cite[Theorem~1]{ES} obtained \(p_k<q_{k+1}\) over arbitrarily
long initial ranges of \(k\). For permutation-invariant inputs
the optimized coherent information per use converges to \(q_1\)
\cite[Corollary~3]{KLS}. For classical communication, Hastings
\cite{Hastings} disproved additivity of the Holevo information.
The gain in two uses can be arbitrarily large \cite{WangGap,CLW}.
Even the classical capacity of two channels used together can
exceed the sum of their capacities by an amount linear in the number
of input qubits \cite{WangExt}.

Theorem~\ref{thm:main} answers the question of uniform
computability \cite{Review}. For a computable superadditive sequence \((a_n)\),
the limit of \(a_n/n\) may itself be noncomputable
\cite[Corollary~22 of the preprint]{BBD}. Whether this happens for
the capacity of a single rational quantum channel remains open.

Elkouss and P\'erez-Garc\'ia \cite{EP} proved noncomputability for
classical channels with finite memory. For classical memoryless
channels, Boche and Deppe \cite[Theorem~22 of the preprint]{BD}
showed that zero-error capacity fails to be Banach--Mazur
computable. It can map a computable sequence of transition
matrices to a noncomputable sequence of capacities.
Bhattacharyya, Mehta and Zhao \cite[Corollaries~3.13 and 4.2]{BMZ}
proved that estimating quantum capacity from a circuit is hard for
the quantum Merlin--Arthur class (QMA). They also proved undecidability
for one-shot zero-error communication with restricted entanglement
assistance. Here we allow vanishing error without assistance.

We prove Theorem~\ref{thm:main} in two steps. Section~\ref{sec:shares}
shows how to compute \(h_\infty\) with an estimator for any one of
the three capacities. We then show that computing \(h_\infty\)
would decide whether a test of finite permutations can accept with
probability arbitrarily close to one. This problem is undecidable
\cite{BCLV,BCV,LTV}.

The test samples a uniform point and asks which products of the
permutations fix it. We encode permutations of \(n\) points by
Bell pairs across \(n\) channel uses. For the converse we recover
a matching between two arrays of measurement outcomes on an
arbitrary entangled input. The matching can depend on the outcomes,
so revealing it could cost order \(n\log n\) bits. We reveal only
the sets of indices it pairs, at a cost of order \(n\) bits
(Secs.~\ref{sec:perms}--\ref{sec:gap}). Section~\ref{sec:decay}
relates \(h_\infty\) to decoding above capacity.
Section~\ref{sec:positive} shows why no computable cutoff suffices
to test transmission of a single qubit or private bit.

\section{From minimum output entropy to three capacities}\label{sec:shares}

Given \(\mathcal N\) and an integer \(L\ge2\), we construct
\(\mathcal M_L\) whose three block rates all approximate a known
constant minus \(h_n(\mathcal N)\). Sending the output of
\(\mathcal N\) to the environment gives the minus sign. We encode
the complementary output and an auxiliary input in \(2L+1\)
shares and withhold one random share from the receiver.

A maximally mixed auxiliary input gives the lower bound on \(q_n\).
For the upper bound on \(c_n\), the auxiliary input may be entangled
with every other register. We randomize it and combine a purity
estimate as in Smith and Smolin \cite{SS} with a cyclic average
over the omitted shares.

\subsection{Sharing the output}

Choose an isometry \(V:A\to E\otimes B\) with
\(\mathcal N(\rho)=\operatorname{Tr}_B V\rho V^*\). Pad \(B\)
to \(b\ge1\) qubits and put \(m=2L+1\). The sender supplies
\(A\) and an auxiliary register \(K\) of \(s=(m-1)b\) qubits.

The Pauli operator \(X^uZ^v\) flips bits according to \(u\)
and phases according to \(v\). Its label \((u,v)\) ignores the
overall phase. A real Clifford is a real unitary that permutes
the Paulis up to signs under conjugation. Apply \(V\) to \(A\)
and a uniform real Clifford \(U\) from the group below to \(K\).
Label the computational bases of \(B,K\) by \(x\) and
\((k_1,\ldots,k_{m-1})\), respectively, with each string in
\(\mathbb F_2^b\) over the binary field. Split \(BK\) into \(m\)
shares by the basis permutation
\[
 (x,k_1,\ldots,k_{m-1})\longmapsto
 \left(x+k_1,\ldots,x+k_{m-1},x+\sum_{i=1}^{m-1}k_i\right)
 \quad\text{over }\mathbb F_2^b .
\]
Since \(m\) is odd the outputs sum to \(x\) and hence determine
every \(k_i\). Choose \(j\) independently and uniformly in \([m]\).
Send \(E\) and share \(j\) to the environment and the other shares
to the receiver. Both learn \(f=(U,j)\) through classical registers
called flags. With branch isometry \(W_f\) and probability \(w_f\),
the dilation of \(\mathcal M_L\) is
\[
 \sum_f\sqrt{w_f}\,|f\rangle_F|f\rangle_{F'}\otimes W_f .
\]
Tracing out either flag makes the other classical. The receiver gets
\(F\), the environment \(F'\). Choices are independent across uses.

\begin{proposition}\label{prop:transfer}
For every \(n\), writing \(a_n=(m-2)b-h_n(\mathcal N)\),
\[
 a_n\le q_n(\mathcal M_L)\le p_n(\mathcal M_L)\le c_n(\mathcal M_L)
 \le a_n+\frac{h_n(\mathcal N)+1}{L}.
\]
The bounds persist in the limit, with \(q_n,p_n,c_n,h_n\)
replaced by \(Q,P,C,h_\infty\), respectively.
\end{proposition}

\begin{proof}
\emph{Coherent information.}
After encoding, a Pauli on \(B\) alone acts by the same Pauli on
all \(m\) shares. A bit flip changes each share, and a phase flip
uses their sum. With \(K\) maximally mixed, tracing out even one
share therefore removes every nonidentity term of the Pauli expansion
on \(B\), coefficient by coefficient with any reference. See also
the encoding in \cite{OTZF}.

Take an input attaining \(h_n(\mathcal N)\) on \(A^n\) and independent
maximally mixed \(K^n\). Apply this observation separately to the
retained and omitted shares, with \(E^n\) as reference. At fixed
flags the receiver has entropy \(n(m-1)b\). The omitted shares
are maximally mixed and independent of \(E^n\), so the environment
has entropy \(nb+nh_n\). The flag entropies cancel.

\emph{A purity bound for \(L+1\) shares.}
The cyclic average below will bound the entropy received for each
signal using fewer shares. Fix \(L+1\) shares at each use and let
\(T\) be their union. For any joint input \(\rho\) on \((BK)^n\),
the reduced state \(\sigma_T\) after encoding satisfies
\[
 \mathbb E_U S(\sigma_T)\ge nLb-n .
\]
Here \(U\) denotes the tuple of independently chosen unitaries.
We take the entropy before averaging over these public choices.

We first bound the probability that a fixed Pauli survives the
partial trace at one use. For this we need the orbits of the real
Clifford group on Pauli labels (see also Ref.~\cite{HFGW}).
The group is generated by Hadamards, invertible binary linear basis
permutations and controlled phase gates \(\operatorname{diag}(1,1,1,-1)\).
It permutes signed Paulis with kernel contained in \(\{\pm I\}\), hence
is finite. On nonzero labels it is transitive at fixed \(u\cdot v\),
which distinguishes symmetric from skew Paulis. If \(u=0\), interchange
\(u,v\) by Hadamards. A linear permutation then sends \(u\) to the
first basis vector and acts on \(v\) by the inverse transpose.
Controlled phases clear all but the first entry of \(v\).
Each nonzero orbit contains at least \((2^s-1)2^{s-1}\) labels, counting only
\(u\ne0\).
A uniform group element sends a fixed label uniformly over its orbit.

Pull an output Pauli back through the encoding. Its label on \(B\)
is the sum of its share labels, since both have the same commutation
signs against every Pauli on \(B\). For fixed \(B\) label there are
\(4^{Lb}\) possible labels supported within the selected \(L+1\)
shares. The first \(L\) labels determine the last.

Write \((u_i,v_i)\) for the share labels. Real Clifford gates
preserve the parity \(\sum_i u_i\cdot v_i\). Fix all but the first
two labels. Adding the same pair \((a,c)\) to both preserves
their sum and changes the parity by
\(a\cdot(v_1+v_2)+c\cdot(u_1+u_2)\).
Unless the two labels agree, this linear form takes both values
equally often as \((a,c)\) runs over all translations.
Since \(L\ge2\), the first two labels are free among the
\(4^{Lb}\) choices, so they agree in a fraction \(4^{-b}\)
of them. Thus the fraction with any prescribed parity is
at most \((1+4^{-b})/2\).

A Pauli survives the partial trace exactly when it acts trivially on
all discarded shares. A nonidentity Pauli on \(B\) alone never survives.
For a label nontrivial on \(K\), the orbit bound therefore gives
survival probability at most
\[
 \alpha=\frac{4^{Lb}(1+2^{-2b})}{2(2^s-1)2^{s-1}} .
\]
Put \(d_0=2^{mb}\). For a Pauli with support exactly
\(H\subseteq[n]\), independence of the unitaries bounds the survival
probability by \(\alpha^{|H|}\), regardless of the input. To sum
the squared coefficients \(|\operatorname{Tr}\rho P|^2\) on that
support we include all Paulis supported \emph{within} \(H\).
By orthogonality their sum is \(d_0^{|H|}\operatorname{Tr}\rho_H^2\),
where \(\rho_H\) is the marginal. Thus
\[
 2^{n(L+1)b}\mathbb E_U\operatorname{Tr}\sigma_T^2
 \le \sum_{H\subseteq[n]}(\alpha d_0)^{|H|}\operatorname{Tr}\rho_H^2
 \le (1+\alpha d_0)^n .
\]
Since \(s\ge4b\),
\[
 2^{-b}(1+\alpha d_0)=2^{-b}+\frac{1+2^{-2b}}{1-2^{-s}}
 \le 2^{-b}+\frac1{1-2^{-2b}}<2 .
\]
Combining the two bounds and applying Jensen's inequality to
\(S(\sigma)\ge-\log\operatorname{Tr}\sigma^2\) gives the claimed
mean entropy.

\emph{Cyclic averaging.}
Fix any pure input \(\omega\) on \(A^nK^n\), allowing entanglement
both between registers and across uses. The marginal on \(R=E^n\)
is independent of the flags, with
\(S(R)=S(\mathcal N^{\otimes n}(\omega_{A^n}))\ge nh_n\).
For fixed unitaries consider the pure state just before routing.
Given the omissions \(J=(j_1,\ldots,j_n)\), let \(G_t\) collect share
\(j_i+t\) modulo \(m\) at use \(i\), for \(0\le t<L\).
These groups are disjoint. Let \(T\) contain the remaining \(L+1\)
shares at each use. Expand the joint entropy of the groups
conditional on \(R\) by the chain rule. Dropping earlier groups
from each conditioning set by strong subadditivity \cite{LR} and
using purity gives
\[
 \sum_{t=0}^{L-1} S(RG_t)
 \ge (L-1)S(R)+S(RG_0\cdots G_{L-1})=(L-1)S(R)+S(T).
\]
The receiver gets \(Y_{\rm ret}\), the complement of \(RG_0\),
so \(S(Y_{\rm ret})=S(RG_0)\). For fixed input and unitaries the
shift \(J\mapsto J+t\) permutes \([m]^n\) and takes \(G_0\) to
\(G_t\) without changing the state before routing. All \(L\) terms
therefore have the same mean over \(J\). For each \(J\) the set
\(T\) is fixed independently of \(U\), so averaging next over
\(U\) lets us use the entropy bound for \(T\). Hence
\[
 S(Y_{\rm ret}\mid F^n)=\frac1L\mathbb E\sum_{t=0}^{L-1}S(RG_t)
 \ge nb+(1-1/L)nh_n-n/L.
\]
By concavity the same bound holds for every mixed signal. For an
ensemble with label \(X\), the receiver gets \(Y=Y_{\rm ret}F^n\).
Independence of the flags from \(X\) and the dimension of the
retained shares give
\(I(X:Y)=I(X:Y_{\rm ret}\mid F^n)\le n(m-1)b-S(Y_{\rm ret}\mid F^n X)\).
Apply the bound to each signal and divide by \(n\). Taking limits
gives the capacity inequalities.
\end{proof}

The Clifford matters even for large \(m\). With random omission
alone, Appendix~\ref{sec:example} gives \(P-Q\ge1-2/m\).

\subsection{Effective construction and accuracy}\label{sec:effective}

Two features of the construction matter for computability.
We need a rational isometry for \(\mathcal N\), and the public
flags must fit in \(O(s)\) bits to obtain the promised error bound.

Let \(J_{\mathcal N}\) be the unnormalized Choi matrix over \(\mathbb Q(i)\).
Choose a column \(v\) with positive diagonal entry \(a/c\), for
positive integers \(a,c\). By Lagrange's four-square theorem we can
find integers \(t_1,\ldots,t_4\) with \(\sum_j t_j^2=ac\) by finite
search. Subtract
\[
 \frac ca vv^*=\sum_{j=1}^4
 \left(\frac{t_j}{a}v\right)\left(\frac{t_j}{a}v\right)^* .
\]
The Schur complement leaves a positive semidefinite matrix of rank
one less, with the chosen row and column zero. Iterating to zero and
reshaping the nonzero vectors gives at most \(4\operatorname{rank}(J_{\mathcal N})\)
Kraus operators \(K_i\) over \(\mathbb Q(i)\), real for real \(J_{\mathcal N}\).
Thus \(V=\sum_i K_i\otimes|i\rangle\) is a rational isometry for
\(\mathcal N(\rho)=\sum_i K_i\rho K_i^*\).

Enumerate the real Clifford group by closing its generators under
multiplication. Each word is an integer matrix times a power of
\(1/\sqrt2\), so conjugation by it is rational. We can use a
smaller distribution in place of the uniform one. In the purity
estimate, Pauli orthogonality removes all cross terms before we
average. It therefore suffices to preserve the transition probabilities
of individual unsigned Pauli labels.

The \(4^s\times4^s\) transition matrix is an average of permutation
matrices. Whenever they are affinely dependent, move the weights
along a rational dependence until one weight vanishes. This leaves
at most \(16^s+1\) unitaries with rational weights. Sampling from
this distribution independently at each use preserves both bounds
in Proposition~\ref{prop:transfer}. Tracing out \(F'\) leaves a
mixture, so the new channel has a rational Choi matrix, real for
real data.

Fix the tolerance \(\delta>0\) of Theorem~\ref{thm:main}.
A pure input has equal entropies on \(E^n,B^n\), so \(h_n\le b\).
Taking \(L\ge(b+1)/\delta\)
ensures \(c_n-q_n\le\delta\) for every \(n\). To improve the
accuracy while keeping this promise, apply the construction to
\(\mathcal N^{\otimes r}\) with isometry \(V^{\otimes r}\), width \(rb\) and
\(L=\max\{2,\lceil(rb+1)/\delta\rceil\}\). For fixed \(\mathcal N,\delta\) the resulting
larger dimension \(d_r\) satisfies \(\log d_r=O(r^2)\), since
\(s=(m-1)rb=O(r^2)\) and the flags use \(O(s)\) bits. From an estimate
\(x\) of any of the three capacities with error \(e(d_r)\) we obtain
\[
 \left|\frac{(m-2)rb+\delta/2-x}{r}-h_\infty(\mathcal N)\right|
 \le\frac{e(d_r)+\delta/2}{r}.
\]
Here \(h_\infty(\mathcal N^{\otimes r})=r h_\infty(\mathcal N)\).
For \(e(d)=o(\sqrt{\log d})\) the right side tends to zero.
We need no rate of convergence. For all \(r\) in parallel,
approximate the right side until one upper bound lies strictly
below the requested tolerance.

Without the promise, each of the four quantities scales exactly by
\(r\) on tensor powers, by its regularized formula. Thus an algorithm
with error \(o(\log d)\) would likewise give arbitrary accuracy by
applying it to powers of the given channel, of dimension \(d^r\).
For \(d>1\) the error after division is \(e(d^r)/r\to0\).
All four quantities vanish for \(d=1\).
It remains to rule out fixed accuracy for \(h_\infty\).

\section{Finite permutation actions}\label{sec:perms}

The next construction makes the number of points in a permutation
action equal to the channel blocklength. Fix a finite list of
generators. A \emph{finite action} assigns to each generator a
permutation of the same nonempty finite set. A test \(T\) samples
a uniform point and records which words in the generators and
their inverses fix it. The test specifies a finite list of words
and a rational acceptance probability for each string of answers.
Write \(A_n(T)\) for the maximum acceptance probability on \(n\)
points and \(A(T)=\sup_n A_n(T)\).

From a Turing machine \(\mathsf M\) one can compute a test \(T\) and
a rational number \(\lambda_{\mathsf M}>0\). If \(\mathsf M\) halts,
some finite action passes \(T\) with probability one. Otherwise
\(A(T)\le 1-\lambda_{\mathsf M}\). This follows from the subgroup-test
reduction \cite[Theorems~7.3--7.4 and proof of Corollary~7.5]{BCLV}
and the game construction \cite[Theorem~1.1]{BCV}. For the finite-action
formulation see \cite[Theorem~8 and the following paragraph]{LTV}.
We use only the distinction between \(A(T)=1\) and \(A(T)<1\).

For each test \(T\) we construct channels \(\mathcal N_{T,\ell}\)
with computable baseline \(B_*=B_*(T,\ell)\) and scale
\(\tau=\tau(\ell)\to\infty\). Section~\ref{sec:gap} proves that,
for all sufficiently large integers \(\ell\) and a constant \(K_T\)
depending only on \(T\),
\[
 \left|h_n(\mathcal N_{T,\ell})-B_*-\tau(1-A_n(T))\right|\le K_T
\]
simultaneously for all \(n\). Taking the infimum over \(n\) gives
the same estimate with \(h_\infty\) and \(A(T)\). After subtracting
\(B_*\) and dividing by \(\tau\), the error tends to zero.

Each point is a channel use, or \emph{site}. For each permutation
give every site two registers, called \emph{ports}. Pair the first
port at a site with the second at its inverse image. Put a Bell
state on each pair, the uniform superposition of equal computational
basis strings. Measuring both ports at one site gives identical
strings at a fixed point and independent uniform strings elsewhere.
Only the input couples sites. A channel use can therefore compare
a permutation with the identity at its own site, but it cannot
follow a word from site to site. We give each word a pair of ports
and use short relations to enforce agreement with its letters.

\emph{Relations of length two and three.}
Compose permutations in traversal order. Introduce a symbol and
its formal inverse for each generator and each distinct prefix of
length at least two. A nonempty tested word thus has a representative
symbol. Empty words always fix the point. Use relations \(ab=1\)
for inverses. To extend a prefix \(a\) by a letter \(b\), impose
\(abc=1\), where \(c\) represents the inverse of the new prefix.

Give each symbol a vertex. For each relation draw a cycle
\(a\to b\to a\) or \(a\to b\to c\to a\) on fresh vertices, one
per occurrence. A step applies the permutation at its target, so
the second cycle starting at \(a\) gives the cyclic rotation \(bca\).
To identify an occurrence \(o\) with its symbol \(a\), add a fresh
vertex \(h\) and impose \(oh=ha=1\) by opposite arrows.
There are no loops or parallel arrows. The only simple directed
cycles of lengths two and three are those specified above. The two
neighbors of each \(h\) are nonadjacent, and deleting all such
vertices leaves disjoint occurrence cycles and isolated vertices.

Call the vertices \emph{types}, adding a dummy vertex if needed
to make their number \(k\) positive. Let \(\Delta_0\) be one plus
the largest in- or out-degree, allowing for an equality check.
Assign a permutation \(\sigma_s\) of \([n]\) to each type \(s\).
The \emph{defect} \(D_c\) of a directed cycle \(c\) is the fraction
of points moved by its product. Changing the starting vertex
conjugates the product, so the defect is unchanged.
Put \(D_j=\sum_{|c|=j}D_c\), counting cycles up to rotation.
The acceptance probability \(\operatorname{Acc}(\sigma)\) on the
representatives satisfies, for a constant \(C_T\) depending only on \(T\),
\begin{equation}\label{eq:1}
 \operatorname{Acc}(\sigma)\le A_n(T)+C_T(D_2+D_3).
\end{equation}
The normalized Hamming distance between two permutations is the
fraction of points where they disagree. It is invariant under
composition on either side. The permutations for \(o\) and \(a\) are each
within the corresponding two-cycle defect of \(\sigma_h^{-1}\).
Their distance is therefore at most the sum of those defects.
Replace the occurrences by their symbols in each relation.
The triangle inequality bounds the resulting error by the original
defect plus the replacement errors. Induction on prefix length now
bounds the distance from each representative to the word in the
assigned generators by \(O_T(D_2+D_3)\), where the implicit constant
depends only on \(T\). A fixed-point bit changes
only where the two permutations disagree. Summing over the tested
words gives \eqref{eq:1}. Conversely, every action extends to an
assignment with all defects zero.

At site \(v\in[n]\) use a pair of ports \(A_{v,s},B_{v,s}\) for
each \(s\in[k]\). There are \(N=kn\) ports on each side \(A,B\).
Through Sec.~\ref{sec:gap}, \(d=119b\) counts qubits per port,
with \(b\ge10\) even, and \(D=dN\) counts qubits per side.
A \emph{typed Bell input} pairs \(A_{v,s}\) with
\(B_{\sigma_s^{-1}(v),s}\) in a Bell state. Thus comparing \(A_{v,s}\) with
\(B_{v,t}\) links the pair rooted at \(v\) to the one rooted
at \(\sigma_t(v)\). The channel never uses these permutations.

Unless stated otherwise, the channel flags its input-independent
choices, made independently across sites. Through Sec.~\ref{sec:test}
we compute entropies and mutual informations at fixed flags and
then average. Section~\ref{sec:gap} adds the flag entropy. By
concavity we may minimize over pure inputs with arbitrary
entanglement across ports and sites.

\section{Marginal entropy from Pauli masks}\label{sec:rigidity}

Every Bell pairing has maximally mixed marginals on both sides.
To test this property we adapt the Pauli masks of Ref.~\cite{WangExt}.
The \emph{entropy deficit} of a state is its relative entropy to
the maximally mixed state, or equivalently its shortfall from
maximum entropy. By data processing, applying the same channel to
\(\rho,\sigma\) cannot increase their relative entropy
\(\operatorname{Tr}\rho(\log\rho-\log\sigma)\).

A \emph{mask} keeps the Pauli coefficients in a label subspace
\(U\) and erases the rest. On a port the labels form a binary
space of dimension \(2d\) with symplectic form \(J\).
Paulis with labels \(a,b'\) commute exactly when
\(a^{\mathsf T}Jb'=0\).
The mask \emph{twirls}, or averages Pauli conjugations, over
the displacement space \(J^{-\mathsf T}U^\perp\), where
\(U^\perp\) is the dot-product annihilator. The flag reveals
\(U\) but hides the displacement.

A subspace is nondegenerate if the restricted commutation form has
zero kernel. In dimension \(2s\), a symplectic basis of such a
subspace identifies its Paulis with those on \(s\) qubits of the
port. They span the full matrix algebra on these qubits, a
\emph{factor}. The operators on the remaining qubits form its
\emph{commutant}. The mask leaves the factor intact and replaces
the remaining qubits by the maximally mixed state.

For the two \emph{ordinary masks}, split the label space into
60 nondegenerate blocks in direct sum. Their dimensions are
\(2d_i\), with \(d_i=r=2b\) for \(i\le59\) and \(d_{60}=b\).
Different blocks need not commute. On the first port \(P_0\)
retains each block with probability \(1/2\). On the second \(Q_0\)
retains a uniform \(d_i\)-dimensional subspace of each block,
using complex conjugate Paulis. Choices are independent across
blocks, ports and sides. At fixed masks a Bell pair has entropy
\[
  2d-\sum_{i\ \mathrm{retained\ by}\ P_0}d_i .
\]
Indeed, the intersection of the retained spaces has dimension
\(\sum_{i\ \mathrm{retained\ by}\ P_0}d_i\). The sum of the
displacement spaces has the complementary dimension, and distinct
Bell displacements are orthogonal. This formula holds for \emph{any} choice of the
half-dimensional spaces.

Averaging gives \(3d/2\) bits per Bell pair and \(3D/2\) for any
pairing of the \(N\) first ports with the \(N\) second ports.

We also use a channel symbol for its output register. Thus
\(S(P_0^{\otimes N}Q_0^{\otimes N})\) denotes the mean joint output
entropy at fixed masks. A \emph{flagwise complement} takes the
complementary channel separately at each fixed mask.

\begin{lemma}\label{lem:rigidity}
The blocks can be chosen effectively so that for every pure input on the \(N\)
pairs of ports, writing
\[
 G=S(P_0^{\otimes N}Q_0^{\otimes N})-3D/2,\qquad
 \Delta=D-S(A)=D-S(B),
\]
we have, with absolute constants \(c_*,C_*\),
\begin{equation}\label{eq:2}
 G\ge -c_* N,\qquad \Delta\le C_*(G+c_* N).
\end{equation}
Both \(Q_0^{\otimes N}\) and its flagwise complement have mean entropy at least
\(D-180N\) on every input.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:rigidity}]
We first choose the blocks so that any union lies in a tensor
factor of nearly the same width. A purity estimate with a reference
then bounds the mutual information between a factor and its
commutant in \eqref{eq:3}. A single such bound would allow a
product of pure states. We use factors that act on common qubits
in different bases to force high entropy on the entire marginal.

\subsection{Choice of blocks}
We build the first 59 blocks from three control registers and 56
helper registers, each of \(r\) qubits. The last block, called the
payload, will carry the \(b\) bits read in Sec.~\ref{sec:readout}.
All sums of bit strings are over \(\mathbb F_2\). In each of the
eight choices of computational or Hadamard basis on the three controls, denote the
respective outcomes by \(x,y,z\). Assign a separate helper to each of the seven
maps
\[
 (u,v)=(x+z,y),\quad (y+z,x),\quad (x+\mathsf{L}y,z)
 \qquad (\mathsf{L}\in\mathcal L).
\]
Here \(\mathcal L\) consists of the identity and four invertible binary matrices,
with repetitions allowed, chosen so that every subspace \(U\subseteq\mathbb
F_2^r\) satisfies
\[
 \dim U-\dim\bigcap_{\mathsf{L}\in\mathcal L}\mathsf{L}^{-1}U
 \ge 0.3\min(\dim U,r-\dim U).
\]
Choose the four matrices independently and uniformly among
invertible matrices. Failure requires
nested spaces \(V\subseteq U\) of dimensions \(j\le i\) with
\(i-j<0.3\min(i,r-i)\) and \(\mathsf{L}V\subseteq U\) for all four. There are at most
\(16\cdot2^{i(r-i)+j(i-j)}\) such pairs by the Gaussian binomial formula and
\(\prod_{s\ge1}(1-2^{-s})>1/4\). For each linear map the probability that \(\mathsf{L}V\subseteq U\) is at most
\(2^{-j(r-i)}\) by exposing a basis. Since \(j\ge0.7i\) and \(i-j\le 0.3(r-i)\),
the exponent \(i(r-i)+j(i-j)-4j(r-i)\) is at most
\(-1.59i(r-i)\). Only \(1\le i<r\) can fail. Summing over
\(i,j\) bounds the failure probability by \(16r^2 2^{-1.5(r-1)}<1\)
since \(r\ge20\).

Keep the control blocks. For each helper conjugate its algebra by the controlled
phase \(R v\) followed by the controlled shift \(u\), with \(R\) an invertible
binary matrix chosen separately for that helper. Call this the graph block. Its
Pauli of coordinates \(s,t\) is the product of the control sign
\((-1)^{s\cdot u+t\cdot v}\) and the helper Pauli of phase \(s\) and shift
\(R^{-\mathsf T}t\), up to scalar phase. Projection onto each helper shows that
the 59 blocks are in direct sum and span the space of controls and helpers, called
the old space.

Adjoin \(b\) qubits for the payload. To couple them to the controls,
let \(\mathsf F(w)\) flip the first control by \(w\in\mathbb F_2^r\), with the
following corrections. On each helper using the computational basis
of the first control, shift by \(w\) if \(x\) enters \(u\), or apply
phase \(Rw\) if \(x\) enters \(v\). These corrections cancel exactly
the changes of the graph signs. Thus the \(\mathsf F(w)\) commute with every
graph and with each other, and pair only with the computational
generators of the first control.

For the usual Pauli lists \(\widetilde X,\widetilde Z\) on the new
qubits, take as payload generators
\[
 \mathsf X_i=\widetilde X_i \mathsf F(e_i),\qquad
 \mathsf Z_i=\widetilde Z_i \mathsf F(e_{b+i})\qquad(1\le i\le b),
\]
where \(e_i\) are coordinate vectors. Projection onto the new qubits
shows that the payload is in direct sum with the old space. The two
lists have the usual Pauli pairings. Because the \(\mathsf X_i\) are independent and commute, we may
complete their labels to a symplectic basis and take them to be
diagonal Pauli operators in the chosen coordinates. Their joint
eigenvalues encode \(b\) bits.

\emph{Small radicals.}
The radical of a subspace is the kernel of its restricted
commutation form. We choose the matrices \(R\) so that every
union of blocks has radical dimension at most \(240\).

First eliminate the selected control blocks. The payload pairs
only with the computational generators of the first control,
so the Schur correction to the payload vanishes. We can thus
eliminate the payload too, if present. The couplings between
distinct blocks are fixed by the control signs. The only
remaining dependence on the matrices \(R\) is in the diagonal
graph blocks \((s,t)\mapsto(Mt,M^{\mathsf T}s)\), where
\(M=R^{-\mathsf T}\). Choose the \(M\)'s independently and
uniformly among invertible matrices. For one block,
\[
 \sum_{s,t}\max_{a,c}\Pr\{Mt=a,\ M^{\mathsf T}s=c\}
 \le 1+2+\frac{2^r-1}{2^{r-1}-1}\le6 .
\]
The three terms count zero, one and two nonzero inputs. In the last case, given
\(a\), the nonzero \(c\) is uniform subject to \(c\cdot t=s\cdot a\).
For any proposed kernel vector, the fixed part of the matrix
prescribes one target pair \((a,c)\) per graph block. Independence
lets us multiply the probability bounds. Summing over vectors
gives expected kernel size at most \(6^{56}\) for each union.
The expected sum over all unions is at most \(2^{60}6^{56}<2^{240}\),
so the required choice exists and can be found by finite search.

\subsection{Entropy with a reference}
Let \(\Omega\) index the \(60N\) blocks on either side, with the
width \(d_i\) inherited from the corresponding block at its port.
For \(U\subseteq\Omega\) call the span of the selected blocks a
\emph{block union} of width \(w(U)=\sum_{i\in U}d_i\).
A label has support \(U\) if its nonzero block components are
exactly those in \(U\). On the second side choose a factor \(B_U\)
containing all Paulis supported within \(U\). It needs at most
\(w(U)+120N\) qubits. Indeed, the radical has dimension at most
\(240N\), and adjoining a symplectic partner for each of its basis
vectors makes the enlarged space nondegenerate.

Write \(Y_0\) for the joint output of \(Q_0^{\otimes N}\) on \(B\).
For any reference \(E\) and input \(\rho_{EB}\),
\[
 2^D\,\mathbb E\operatorname{Tr}\rho_{EY_0}^2
 \le 2^{180N}\max_U\operatorname{Tr}\rho_{EB_U}^2 .
\]
Put \(w=w(U)\). A Pauli of block support \(U\) on \(B\) survives
with probability \(\prod_{i\in U}(2^{d_i}+1)^{-1}\le2^{-w}\).
Orthogonality expresses the left side as the sum of the squared
Hilbert--Schmidt norms of \(\operatorname{Tr}_B[(I\otimes\overline
W)\rho_{EB}]\) over Paulis \(W\), weighted by survival probability.
Completing each support to the full Pauli basis of \(B_U\) bounds
its unweighted sum by \(2^{w+120N}\operatorname{Tr}\rho_{EB_U}^2\).
The survival factor cancels \(2^w\). There are \(2^{60N}\) supports.

Every marginal has purity at most one, so Jensen's inequality gives
\(S(EY_0)\ge D-180N\). Take \(E\) trivial for the ordinary bound.
If \(E\) purifies \(B\), the joint entropy equals the complementary
output entropy at each flag.

For a union \(U\) on \(A\), write \(P_U\) for the masked output retaining \(U\) and put
\[
 g_0(U)=S(P_UY_0)-2D+\sum_{i\in U}d_i .
\]
Use a factor enclosing \(U\) on \(A\) as the reference. Restoring
its mixed spectators adds at least \(D-w(U)-120N\) bits. Twirling
down to \(U\) can only increase entropy. Combining this with the
\(D-180N\) bound gives \(g_0(U)\ge-300N\).

\emph{A chord bound.}
As a function \(f\) of the retained space, entropy is submodular,
meaning that \(f(U)+f(V)\ge f(U\cap V)+f(U+V)\), even with a
reference. To see this, first take \(U,V\) to be displacement spaces.
Write \(\rho_U\) for the state after twirling by \(U\).
For \(W\subseteq U\), twirling \(\rho_W\) by \(U\) gives \(\rho_U\)
and leaves \(\log\rho_U\) invariant on its support. Thus
\(\operatorname{Tr}\rho_W\log\rho_U=\operatorname{Tr}\rho_U\log\rho_U\),
so the entropy gain equals the relative entropy of \(\rho_W\)
with respect to \(\rho_U\). Taking \(W=U\cap V\) and twirling
both states by \(V\) gives \(\rho_V,\rho_{U+V}\). Data processing
bounds the second gain by the first. Passing to retained spaces
interchanges sums and intersections.

For block unions this is ordinary submodularity on sets. Let \(S_t\)
be a Bernoulli subset of \(\Omega\), including each element independently
with probability \(t\). The mean \(\mathbb E f(S_t)\) is concave in
\(t\) since its second derivative sums nonpositive mixed differences.
Consequently
\[
 \mathbb E f(S_t)\ge(1-t)f(\varnothing)+tf(\Omega).
\]
For a supermodular function the inequalities reverse. We call the
mean at \(t=1/2\) the fair mean.

Let \(\bar f\) be the fair mean of a submodular function \(f\)
on subsets of \(\Omega\). Fix the sample on \(U^c\) and apply the
chord to the choices in \(U\). Applying it again on \(U^c\) at
both endpoints gives
\[
 4\bar f\ge f(\varnothing)+f(U)+f(U^c)+f(\Omega).
\]
Apply this to \(g_0\), whose fair mean is \(G\). For a nondegenerate
union \(U\) generating a factor \(F\), we obtain
\[
 S(F\mid Y_0)=g_0(U)-g_0(\varnothing)
 \le 4G-2g_0(\varnothing)-g_0(U^c)-g_0(\Omega)
 \le 4G+1200N ,
\]
since \(g_0\ge-300N\) on every union, including the empty one.

\emph{Decoupling from the commutant.}
Let \(F'\) be the tensor commutant of \(F\) in \(A\). We claim
\begin{equation}\label{eq:3}
 I(F:F')\le 2S(F\mid Y_0)+360N .
\end{equation}
The maximum in the purity estimate ranges over many factors of
\(B\). We need one bound that holds for all of them. Denote the
largest eigenvalue of a state by \(\|\cdot\|_\infty\). For a
pure state \(\psi\) on \(FF'B\) and any split \(B=U U'\),
\[
 \|\psi_{FU}\|_\infty\le
 \sqrt{\|\psi_F\|_\infty\|\psi_{F'}\|_\infty\operatorname{rank}\psi_B}.
\]
The left side is the largest squared overlap with a product vector
across \(FU:F'U'\). Write the two factors in Schmidt form as
\(\sum_i\sqrt{p_i}|i,u_i\rangle\) and \(\sum_j\sqrt{q_j}|j,v_j\rangle\).
Set \(a_{ij}=\|\langle i,j|\psi\rangle\|^2\) and \(c_{ij}=\langle
u_i,v_j|P|u_i,v_j\rangle\), where \(P\) projects onto the support of \(\psi_B\).
The vector \(\langle i,j|\psi\rangle\) lies in the range of \(P\).
Projecting \(|u_i,v_j\rangle\) onto that range and applying
Cauchy--Schwarz bounds the squared overlap by
\[
 \left(\sum_{ij}\sqrt{p_i q_j a_{ij}c_{ij}}\right)^2
 \le\left(\sum_{ij}\sqrt{p_iq_j}\,a_{ij}\right)
    \left(\sum_{ij}\sqrt{p_iq_j}\,c_{ij}\right).
\]
The row and column sums of \(a_{ij}\) are bounded by
\(\|\psi_F\|_\infty\) and \(\|\psi_{F'}\|_\infty\), respectively.
Cauchy--Schwarz therefore bounds the first factor by
\(\sqrt{\|\psi_F\|_\infty\|\psi_{F'}\|_\infty}\).
It bounds the second by \(\sqrt{\operatorname{rank}\psi_B}\), since
\(0\le c_{ij}\le1\) and \(\sum c_{ij}^2\le\sum c_{ij}\le\operatorname{Tr}P\).

We next pass from the largest eigenvalue to entropy. For a marginal
\(\rho\), its typical subspace at length \(j\) is spanned by the
eigenvectors of \(\rho^{\otimes j}\) with eigenvalues \(\lambda\)
satisfying \(|-j^{-1}\log\lambda-S(\rho)|\le\epsilon_j\).
Choose \(\epsilon_j\to0\) slowly
enough that the total weight tends to one by the law of large numbers.
Project \(j\) independent copies onto the three marginal typical
subspaces of \(F^j,(F')^j,B^j\). These projections
commute and succeed jointly with probability \(1-o(1)\). After normalization the
first two marginal norms are at most \(2^{-j(S(F)-o(1))}\) and
\(2^{-j(S(F')-o(1))}\), since projecting other systems can only decrease the
unnormalized marginal. The last rank is at most \(2^{j(S(B)+o(1))}\). Apply
the reference estimate to \(jN\) ports with reference \(F^j\).
Each enclosing factor gives a split of \(B^j\). Since \(S(B)=S(FF')\)
and \(\operatorname{Tr}\sigma^2\le\|\sigma\|_\infty\) for a state,
the overlap bound controls every purity in that estimate simultaneously
by \(2^{-jI(F:F')/2+o(j)}\). Jensen's inequality now gives
\[
 S(F^jY_0^j)\ge j\bigl(D-180N+I(F:F')/2\bigr)-o(j).
\]
The projected and original pure states have trace distance \(o(1)\).
At fixed \(N,b\) the logarithm of the output dimension is \(O(j)\),
so returning to the original state changes the mean entropy by
\(o(j)\) \cite{Audenaert}. For the original product state the
left side is \(jS(FY_0)\). Divide by \(j\), let \(j\to\infty\)
and use \(S(Y_0)\le D\) to obtain \eqref{eq:3}.

\subsection{Entropy of the controls}
Set \(\Xi_0=G+c_* N\), with \(c_*\) large enough that \(\Xi_0\ge N\). By \eqref{eq:3}, every
nondegenerate block union has mutual information \(O(\Xi_0)\) with its commutant. We
first use this for arrays of controls and for arrays of one graph per port.

Choose one of the seven maps and arbitrary control bases at each port. In the next
display the variables denote entire arrays. Let \(\Theta\) be the computational-basis
outcome on the chosen helpers, \(R\) the direct sum of their phase matrices and
\(v^*\) the outcome in the basis opposite to that of \(v\). Then
\[
 H(u)\le H(\Theta+u)+O(\Xi_0)\le H(\Theta)+O(\Xi_0)\le H(v^*)+O(\Xi_0).
\]
The helper observable \(\Theta\) commutes with the control algebra.
Also \(\Theta+u\) belongs to the graph and \(u\) commutes with it.
Thus \(I(\Theta:u)\) and \(I(\Theta+u:u)\) are \(O(\Xi_0)\).
For the first inequality use \(H(\Theta+u\mid\Theta)=H(u\mid\Theta)\).
For the second use \(H(\Theta+u\mid u)=H(\Theta\mid u)\).
The graph Pauli formula shows that \(v^*+R^{\mathsf T}\Theta\)
commutes with the graph, as the two signs cancel. Hence
\[
 \begin{aligned}
 H(v^*)&\ge H(v^*+R^{\mathsf T}\Theta\mid \Theta+u,u)\\
       &\ge H(v^*+R^{\mathsf T}\Theta\mid u)-O(\Xi_0)\\
       &\ge H(\Theta\mid u,v^*)-O(\Xi_0)\ge H(\Theta)-O(\Xi_0).
 \end{aligned}
\]
In the first line \(\Theta+u,u\) determine \(\Theta\). In the
second, both \(u\) and \(v^*+R^{\mathsf T}\Theta\) commute with the
graph, so their joint information with \(\Theta+u\) is \(O(\Xi_0)\).
Finally condition on \(v^*\), use invertibility of \(R\) and the
helper--control information bound. All relations hold in the old algebra.

The three control arrays have total correlation
\(H(x)+H(y)+H(z)-H(x,y,z)=O(\Xi_0)\) by \eqref{eq:3} and the
chain rule. Conditioning a sum \(u\) on either summand therefore
bounds its entropy from below by the entropy of the other, up to
\(O(\Xi_0)\). We can choose the basis of \(v^*\) independently
of the summands. Thus the first two maps and the map with
\(\mathsf L=I\) give, up to \(O(\Xi_0)\),
\[
 \max\{H(x),H(z)\}\le H(y),\qquad
 \max\{H(y),H(z)\}\le H(x),\qquad
 \max\{H(x),H(y)\}\le H(z).
\]
Fix \(h=H(x)/N\) in one setting. Varying the three settings
independently shows that every control array and every sum,
including \(x+\mathsf L y\), has entropy \(Nh+O(\Xi_0)\).

\emph{A subspace from small entropy growth.}
Our goal is to prove \(h\ge r-O(\Xi_0/N)\). First we use the small
entropy increase under addition to find a subspace of dimension
close to \(h\) on average. Expansion and uncertainty will then
force this dimension to be close to \(r\).

Choose the bases independently by fair coins and sample a uniform
port. Let \(F_0\) record its index, all settings and all control
outcomes at earlier ports. Now \(x,y,z\) denote the three symbols
at this port. Write \(\epsilon=\Xi_0/N\). The chain rule gives
\(H(x,y,z\mid F_0)=3h+O(\epsilon)\). Conditioning only on the
settings, the index and the past of the first array gives the
upper bound \(H(x\mid F_0)\le h+O(\epsilon)\), and likewise
for \(y,z\). Subadditivity forces each of these three bounds to
be tight up to \(O(\epsilon)\), with conditional total correlation
\(O(\epsilon)\). Each sum also has conditional entropy
\(h+O(\epsilon)\). For the upper bound retain only its own past,
and for the lower bound condition on one summand.

Put \(W=x+z\). Given \(F_0,W\), draw \((x_1,z_1),(x_2,z_2)\)
independently from the conditional law of \((x,z)\). Each cross
pair determines the same sum \(x_1+z_2=x_2+z_1\), which differs
from \(x_1+x_2\) by \(W\). Suppressing the conditioning on \(F_0\),
\[
 H(x_1+x_2\mid W)=H(x_1+z_2\mid W)
 \le I(x_1,z_2:x_2,z_1)\le 2I(x:z)+H(W),
\]
since either cross pair determines \(x_1+z_2\) even without \(W\).
Each pair has entropy at most \(H(x)+H(z)\), and conditional
independence gives joint entropy \(2H(x,z)-H(W)\).
Thus \(H(x_1+x_2\mid F_0,W)-H(x\mid F_0,W)=O(\epsilon)\), using
\(H(x\mid F_0,W)=H(x,z\mid F_0)-H(W\mid F_0)=h+O(\epsilon)\).
Apply the entropic form of Marton's conjecture due to Gowers,
Green, Manners and Tao \cite[Theorem~1.8 of the preprint]{GGMT} to two
copies of the conditional law of \(x\). Writing \(x\bmod U\) for
the coset \(x+U\), we obtain for each value of \(F_0,W\)
a subspace \(U\) with
\[
 2H(x\bmod U)+\dim U-H(x)
 \le 11\big[H(x_1+x_2)-H(x)\big],
\]
where all entropies use that conditional law. Indeed, adding
an independent uniform element of \(U\) makes \(x\) uniform
within its coset, giving entropy \(H(x\bmod U)+\dim U\).
Choose \(U\) deterministically from the conditional law of \(x\).
Since \(H(x)-H(x\bmod U)\le\dim U\), the left side dominates
both \(H(x\bmod U)\) and \(|\dim U-H(x)|\). Averaging gives
\[
 H(x\bmod U\mid F_0,W)=O(\epsilon),\qquad \mathbb E\dim U=h+O(\epsilon).
\]

For every \(\mathsf{L}\in\mathcal L\),
\[
 I(x+\mathsf{L}y:y\mid F_0,W)=H(x+\mathsf{L}y\mid F_0,W)-H(x\mid F_0,W,y)=O(\epsilon)
\]
by the sum bound and \(I(x,z:y\mid F_0)=O(\epsilon)\). Passing
to the quotient cannot increase this mutual information. Once
\(y\) is given, the quotient is a translate of \(x\bmod U\), so
\[
 H((x+\mathsf{L}y)\bmod U\mid F_0,W)
 \le H(x\bmod U\mid F_0,W)+O(\epsilon).
\]
Thus \(H(\mathsf{L}y\bmod U\mid F_0,W)=O(\epsilon)\). Together the five
quotients determine \(y\bmod V\), where \(V=\bigcap_{\mathsf{L}\in\mathcal L} \mathsf{L}^{-1}U\).
Since \(I(y:W\mid F_0)\le I(y:x,z\mid F_0)=O(\epsilon)\),
\[
 h-O(\epsilon)\le H(y\mid F_0,W)
 \le H(y\bmod V\mid F_0,W)+\mathbb E\dim V
 \le O(\epsilon)+\mathbb E\dim V .
\]

\emph{Expansion and uncertainty.}
Hold \(F_0,W\) fixed except for the current \(y\) basis. Its choice affects
neither the law of \(x\) used to select \(U\) nor the state to be measured on the
second control. The two measurements on this conditional state have mean
entropy at least \(r/2\) \cite{MU}. Indeed, dephase the state in
one basis and apply relative entropy monotonicity under measurement
in the other, where the dephased state gives uniform outcomes.
The same \(V\) works for both measurements. Passing to the quotient
costs at most \(\dim V\) bits, so its mean entropy is at least
\((r/2-\dim V)_+\), where \(a_+=\max(a,0)\). Averaging gives
\[
 \mathbb E(r/2-\dim V)_+=O(\epsilon).
\]
Also \(\mathbb E(\dim U-\dim V)=O(\epsilon)\), so expansion gives \(\mathbb
E\min(\dim U,r-\dim U)=O(\epsilon)\). Since
\[
 r-\dim U\le\min(\dim U,r-\dim U)+2(r/2-\dim V)_+,
\]
we have \(h\ge r-O(\epsilon)\). The three control arrays therefore have joint
entropy \(3rN-O(\Xi_0)\) in every choice of settings.

\emph{From the controls to the whole input.}
Here each of the 56 graph factors consists of the corresponding
block across all \(N\) ports. Each graph marginal can be obtained by measuring the controls in their defining
bases, undoing the indicated displacements on the helpers and discarding the
outcomes. The deficit of the outcomes from uniform and their mutual information
with the corresponding helpers are both \(O(\Xi_0)\). Replacing them by independent
uniform bits would depolarize the helpers, since \((u,v)\) is surjective. Relative
entropy monotonicity therefore bounds the graph marginal's deficit by \(O(\Xi_0)\).

Twirling a factor to mixed increases entropy by its marginal deficit plus its
mutual information with the commutant. For each graph this is \(O(\Xi_0)\). Pauli
twirls commute as channels, so data processing bounds the cost of any sequence by
the sum of its individual costs on the original state. The graph twirls together
erase every nonidentity control Pauli, since their signs span both halves of every
control. Restricting the relative entropy to the controls bounds their
marginal deficit by \(O(\Xi_0)\). By \eqref{eq:3} the control twirl also
costs \(O(\Xi_0)\). It erases every nonidentity payload Pauli by the two
cross pairings, so the same argument bounds
the payload twirl. The 60 blocks span the full label space. Twirling them all
costs exactly \(\Delta\), proving \eqref{eq:2}.
\end{proof}

\section{Recovering a matching}\label{sec:readout}

On a Bell input, the two arrays of payload measurements agree
up to a permutation. For an arbitrary input we seek a weaker
property. Given the symbols on any set of ports and the two
matched index sets, we should be able to recover the symbols
on the other set at small entropy cost. The same matching must
work even for sets chosen after seeing both arrays.

\subsection{Three masks with a common classical part}

Order the ports \(i=(v,s)\in[n]\times[k]\) on each side
lexicographically and write \(Z_J=(Z_i)_{i\in J}\) in that order.
Measuring \(\mathsf X=(\mathsf X_1,\ldots,\mathsf X_b)\) on each first
port gives a symbol \(X_i\) of \(b\) bits, with \(0,1\) denoting
eigenvalues \(+1,-1\). The conjugate list on the second port gives
\(Y_i\). We use the joint law of the full arrays \(X,Y\) even
when only some symbols are read. Comparison with the maximally
mixed input gives \(H(X),H(Y)\ge Nb-\Delta\).

Fix \(0<p\le1/4\). Independently at each second port, switch with
probability \(p\) from \(Q_0\) to one of three equiprobable masks.
Each retains the span of the conjugate list in the payload
block and half the label dimensions in each old block. All
retained Paulis commute with the list. In every old block we
choose the three halves to have trivial common intersection. In the first control exclude the first
\(b\) computational generators and retain two of the remaining three
groups of \(b\) generators, omitting a different group each time.
In the other blocks any three halves with trivial intersection suffice.
Write \(Q_p\) for this second output on all ports and \(S\) for the
random set of switches.

At a switch the retained algebra is block diagonal in the sectors
of \(Y_i\), the joint eigenspaces of the conjugate list.
Output the sector label and use the \(\widetilde Z\)'s to
move the residual state to the all-positive sector. They flip the
required eigenvalues and commute with all old blocks. The label makes
this operation reversible on the masked state, even with a reference.

Independently at each first port choose the identity with
probability \(3/5\) and \(P_0\) otherwise. Each block belongs
to the provisional retained set \(V\) with probability
\(\theta=4/5\). Before applying the masks, activate each empty
port with probability \(p\). At an activated port measure \(X_i\)
on the original input instead. With equal probabilities report
\(X_i\) or its hash under a uniform surjective linear map
\(\mathbb F_2^b\to\mathbb F_2^{b/2}\) recorded in the flags.
Let \(a,u\) be the probabilities of a raw and a hashed readout,
respectively, and \(\mu\) the mean fraction of bits read.
The empty mask has probability \((2/5)2^{-60}\), so
\[
 a=u=p\,2^{-60}/5,\qquad \mu=a+u/2.
\]
Write \(M\) for the readouts and \(P\) for the remaining first
outputs. Define a reference value \(B_0\) for the block entropy
and the excess \(g\) above it by
\begin{equation}\label{eq:4}
 B_0=(2-\theta-a-u)D+(1-p)\mu Nb,\qquad g=S(PM Q_p)-B_0 .
\end{equation}
Every Bell pairing gives \(g\le0\). Before activation its mean entropy
is \((2-\theta)D\) by the Bell calculation in Sec.~\ref{sec:rigidity}.
Activation removes the mixed output and adds no uncertainty at a switched
partner. Elsewhere it adds at most the readout width.

For Bell pairs the expected number of readout bits with a switched
partner is \(p\mu Nb\). The next lemma gives a corresponding
information bound for arbitrary pure inputs.

\begin{lemma}\label{lem:readout}
For \(0<p\le 1/[20(1+C_*)]\), with \(C_*\) from \eqref{eq:2}, there is
an absolute \(c_0\) such that on every pure input, with \(\Xi=g+c_0N\),
\begin{equation}\label{eq:5}
 \Xi\ge N,\qquad \Delta=O(\Xi),\qquad I(M:Q_p)\ge p\mu Nb-O(\Xi).
\end{equation}
The implicit constants are absolute, in particular independent of
\(p,b,N\) and the input.
\end{lemma}

\begin{proof}
\emph{Switching the second mask.}
Keep the first masks fair for now and put
\(G_p=S(P_0^{\otimes N}Q_p)-3D/2\). Couple \(Q_p\) and
\(Q_0^{\otimes N}\) to agree off \(S\). At a switch let \(R,R'\)
be the two retained spaces. The noise spaces
\(J^{-\mathsf T}R^\perp,J^{-\mathsf T}(R')^\perp\) have a sum of
codimension \(\dim(R\cap R')\). In block \(i\) the dimension of
the intersection is at most its number of nonzero vectors. Since
the ordinary half is uniform and independent of the switched half,
the expected count is \((2^{d_i}-1)/(2^{d_i}+1)<1\). Each
extra noise generator averages two unitary conjugates and adds
at most one bit of entropy. Completing the sum to the full noise
space thus costs less than 60 bits in expectation per switch.

Fix a first mask of retained width \(l\). Write \(h_p,h_0,h_I,h_D\)
for the joint entropies with, respectively, the switched, ordinary,
identity and completely depolarizing channels on the second side.
Apply submodularity to the two noise spaces and average to obtain
\[
 h_p+h_0\ge 2(1-p)h_0+p(h_I+h_D)-60pN .
\]
For the intersection, removing all noise at the switches gives a
lower bound. For the sum, completing the noise there gives a lower
bound after subtracting the mean completion cost \(60pN\).
Fix all ordinary masks before choosing the switches. In either
bound the noise spaces are then nested as switches are added.
Intersections and sums of spaces correspond to intersections
and unions of switch sets, in reverse order for noise removal.
The chord bound thus interpolates from \(h_0\) to \(h_I\) or
\(h_D\).

The first mask is unital, meaning it preserves the maximally mixed
state. It cannot decrease entropy, so \(h_D\ge2D-\Delta\).
By purity \(h_I\) is the entropy of the complementary first output.
Hilbert--Schmidt orthogonality of the displacements implies that the
complementary mask sends the maximally mixed state to
\(I/2^{2D-2l}\) on the displacement register.
Data processing for relative entropy therefore gives
\(2D-2l-h_I\le\Delta\). Averaging over the first mask, whose mean
retained width is \(D/2\), gives
\[
 G_p\ge(1-2p)G-2p\Delta-60pN .
\]
Hence by \eqref{eq:2} and the bound on \(p\),
\[
 G_p+(c_*+60)N\ge [1-2p(1+C_*)](G+c_* N)\ge (G+c_* N)/2 .
\]
In particular \(\Delta\le2C_*[G_p+(c_*+60)N]\).

\emph{Entropy at the two endpoints.}
On any second input of deficit \(d_0\), both \(Q_p\) and its
complement have mean entropy at least \(D-pd_0-180(1-p)N\).
Before sector extraction, the switched mask and its complement
are both unital. For the complement this follows from orthogonality
of the \(2^d\) displacements. Hence in either output we obtain a
lower bound by leaving the switched inputs untouched.

Purify the input and preassign the ordinary masks. By purity the
new entropy equals that of the reference and the opposite outputs
on \(S^c\), complementary for the direct channel and conversely.
Each port belongs to \(S^c\) independently with probability \(1-p\).
The chord bound gives weight \(p\) to the reference alone, of
entropy \(D-d_0\), and \(1-p\) to the reference with all opposite
outputs, of mean entropy at least \(D-180N\) by purity and
Lemma~\ref{lem:rigidity}.

Put \(K_p=p\Delta+180N\) and
\(g_p(U)=S(P_U Q_p)-2D+\sum_{i\in U}d_i\).
At the empty set the preceding estimate applies to \(Q_p\), and
at the full set purity lets us apply it to the complement. Thus
both endpoint values are at least \(-K_p\). For disjoint \(U,W\),
enlarging \(W\) to \(U^c\) can only increase the submodularity gap.
The fair-mean bound in Sec.~\ref{sec:rigidity} then gives
\[
 \begin{aligned}
 &g_p(U)+g_p(W)-g_p(U\cup W)-g_p(\varnothing)\\
 &\qquad\le g_p(U)+g_p(U^c)-g_p(\Omega)-g_p(\varnothing)
 \le 4(G_p+K_p),
 \end{aligned}
\]
where \(\Omega\) indexes all blocks on one side. Take \(U=V\)
and let \(W\) consist of entire empty ports. Write \(A_W\) for their
original inputs. The mixed spectators and the width terms cancel
on the left, leaving \(I(A_W:P_V\mid Q_p)\).

\emph{Activating the first readouts.}
Applying the chord to the ports upgraded to identity gives
\(\mathbb E g_p(V)\ge(2/5)G_p-(3/5)K_p\). Preassign a raw or
hashed readout to each empty port. For any tuple of these readouts
of width \(w\), we bound the width minus its entropy conditional
on \(P_V Q_p\).

Its marginal deficit is at most \(\Delta\). Conditioning on the tuple
increases the mean second-input deficit by at most \(w\), so the
endpoint estimate bounds its information with \(Q_p\) by \(pw+K_p\).
Given \(Q_p\), its additional information with \(P_V\) is at most
\(4(G_p+K_p)\) by data processing on \(A_W\).

The width minus the conditional entropy of a subtuple given \(P_V Q_p\)
is supermodular in its index set and vanishes at the empty set.
Activation at rate \(p\) therefore costs at most \(p\) times
the full deficit. The full width \(w\) has mean \(\mu Nb/p\).
Activation removes the mixed outputs of the activated ports,
of mean entropy \((a+u)D\). Thus
\(S(PQ_p)=\mathbb E S(P_VQ_p)-(a+u)D\).
Substituting into \eqref{eq:4} and using
\(p\,\mathbb E[pw]=p\mu Nb\) gives
\begin{equation}\label{eq:6}
 \begin{aligned}
 g&=\mathbb E g_p(V)+p\mu Nb-[\mu Nb-H(M\mid P Q_p)]\\
  &\ge(2/5)G_p-(3/5)K_p-p[\Delta+K_p+4(G_p+K_p)] .
 \end{aligned}
\end{equation}
Substitute \(K_p=p\Delta+180N\) and use the bound on \(\Delta\).
Then
\[
 g\ge[2/5-4p-2C_* p(8/5+5p)]G_p-O(N).
\]
Since \(p\le1/20\), we have \(8/5+5p\le2\), so the bracket
lies between \(2/5-4p(1+C_*)\ge1/5\) and \(2/5\).
Together with \(G_p\ge-(c_*+60)N\) this gives
\(g\ge |G_p|/5-O(N)\), including when \(G_p<0\).
We may therefore choose an absolute \(c_0\) so that
\(\Xi\ge N\) and \(|G_p|+\Delta=O(\Xi)\).

It remains to isolate the information with the second output.
Since \(\mathbb E g_p(V)\ge-O(\Xi)\), the bracket on the first
line of \eqref{eq:6} is at least \(p\mu Nb-O(\Xi)\). By the chain
rule it equals \(I(M:Q_p)\) plus the marginal deficit of \(M\) and
\(I(M:P\mid Q_p)\). The last two terms are \(O(\Xi)\) by the
readout bounds above, proving \eqref{eq:5}.
\end{proof}

\subsection{From a quantum output to an array}

Discarding the quantum part of \(Q_p\) in \eqref{eq:5} could lose
the required correlations. Intersecting the three retained spaces
at each switch isolates the exposed symbols. We claim
\begin{equation}\label{eq:7}
 \mathbb E[b|S|-H(Y_S\mid M)]\ge p\mu Nb-O(\Xi).
\end{equation}
At fixed flags let \(Q_R\) denote the joint second output retaining
the label space \(R\) before sector extraction. Its conditional
deficit \(\mathfrak d(R)=D-S(Q_R\mid M)\) is increasing and
supermodular by the twirling argument in Sec.~\ref{sec:rigidity}.
Fix \(S\) and the outside masks. Starting from one string of
variants on \(S\), add \(0,1,2\) modulo three to every entry to
obtain the retained spaces \(R_0,R_1,R_2\). Let \(R_*\) retain
everything on \(S\) with the same outside masks. Two applications
of supermodularity give
\[
 \mathfrak d(R_0\cap R_1\cap R_2)
 \ge\sum_{i=0}^2\mathfrak d(R_i)-2\mathfrak d(R_*),
\]
since the two subspace sums \(R_0+R_1\) and
\((R_0\cap R_1)+R_2\) are contained in \(R_*\).

Each shift permutes the variant strings at fixed \(S\). Thus each
summand has mean \(D-S(Q_p\mid M)\) over all flags, at least
\(I(M:Q_p)\) since \(S(Q_p)\le D\).

Conditioning on \(M\) increases the mean second-input deficit by
\(I(M:B)\le H(M)\). The switches remain independent of this input.
For \(R_*\) the chord bound with identities on \(S\) thus gives
\(\mathbb E\mathfrak d(R_*)\le p(\Delta+H(M))+180(1-p)N\).

On \(S\) the intersection retains just the commuting algebra
generated by the measured Paulis. Its output consists of \(Y_S\)
and maximally mixed spectators. The joint deficit therefore splits
into that of \(Y_S\) given \(M\) and that of the outside outputs
given \(M,Y_S\). For fixed \(S\), the law of \(M,Y_S\) is unchanged
if we postpone the outside masks until after these measurements.
Those masks are still independent and ordinary, so
Lemma~\ref{lem:rigidity} bounds the second deficit by
\(180(N-|S|)\) on average at fixed \(S\), hence by \(180(1-p)N\)
after averaging over \(S\).
Consequently
\[
 \mathbb E[b|S|-H(Y_S\mid M)]
 \ge3I(M:Q_p)-2p(\Delta+H(M))-540(1-p)N .
\]
Using \(H(M)\le \mu Nb\) and \eqref{eq:5} gives \eqref{eq:7}.

The two array deficits are at most \(\Delta\), so \eqref{eq:5}
and \eqref{eq:7} give the hypotheses of Lemma~\ref{lem:sampling}
in Appendix~\ref{app:sampling} with \(\mathcal E=O(\Xi)\).
Its error is \(O(\mathcal E/[u\min(p,1-p)])=O(\Xi/p^2)\)
since \(u=p\,2^{-60}/5\) and \(p\le1/4\). Thus there are
\(\eta\ge0\) and a permutation \(\pi=\pi(X,Y)\) from first to
second ports such that for every random \(T_0\) and \(S_0=\pi(T_0)\),
\begin{equation}\label{eq:8}
 \max\{H(X_{T_0}\mid Y_{S_0},T_0,S_0),\
 H(Y_{S_0}\mid X_{T_0},T_0,S_0)\}\le\eta Nb,\qquad \eta Nb=O(\Xi/p^2).
\end{equation}
The matching rule is fixed before we choose the sets. The sets
may depend on both arrays and on auxiliary randomness.
Each tuple is in its own index order, and the entropies average
over the realized sets. Describing the two sets costs at most
\(2N\) bits, even when describing \(\pi\) would cost order
\(N\log N\) bits.

\section{Testing the matching}\label{sec:test}

We test the matching in \eqref{eq:8} using only local classical
operations. Deletions favor matches within a type, differences
test short relations, and equality checks detect fixed points
hidden by relabelling. Only the proof uses the matching.

Erasing a classical register costs its entropy conditional on the
remaining systems. To bound this cost from above we may measure
any retained first payload. The mask preserves the spectral
projections defining \(X_i\), so these measurements and the
readouts have the joint law used in \eqref{eq:8}.

For integers \(\ell\ge10\) put
\[
 p=1/\ell,\qquad q=p^5,\qquad z=q^2,\qquad b=2/z^4.
\]
Each port proposes, or \emph{nominates}, at most one comparison.
An arrow requires both endpoints to nominate it, each with
probability \(q\), giving probability \(z\). With \(bz^4=2\), a
failed two-cycle costs order \(bz^2\), a failed triangle or hidden
fixed point costs order \(bz^3\), and components with at least four
arrows contribute only \(O(1)\) per port on average.

Here and in Sec.~\ref{sec:gap} the implicit constants depend only
on \(T\). Call \(\ell\) admissible if \(\Delta_0q\le a/2\).
All sufficiently large \(\ell\) are admissible since
\(q/a=5\cdot2^{60}p^4\). The Bell upper bound holds for every
admissible \(\ell\), the converse for all sufficiently large \(\ell\).

\subsection{Matching the types}

Deleting one copy of a symbol can leave the other available.
We choose deletion probabilities to maximize the mean loss for
copies paired within types. At type \(s\), independently erase
each raw first readout and each exposed second symbol with
probability \(\delta_s=p^3s/k\), leaving residual systems intact.
In units of \(b\) bits, a retained first payload, raw readout or
exposed second symbol has width one, a hash has width \(1/2\),
and an unobserved symbol has width zero. The mean widths before
and after deletion are
\[
 x_*=\theta+a+u/2,\quad y_*=p,\qquad
 x_s=x_*-a\delta_s,\quad y_s=p(1-\delta_s).
\]
For two observations of the same uniform symbol, one of which is
either full or absent, their mean joint width under independent choices
is \(f(x,y)=x+y-xy\). Put
\[
 T_{\rm del}=\sum_s[f(x_*,y_*)-f(x_s,y_s)] .
\]
Let \(m\) count indices that \(\pi\) matches to a different type.
The entropy loss is at most
\begin{equation}\label{eq:9}
 nbT_{\rm del}-\frac{ap^7b}{2k^2}\,\mathbb E m+O(p\Xi+N).
\end{equation}

At type \(s\), mark the port with probability \(s/k\), then delete
a marked readout with probability \(p^3\). We restore the second
readouts first. Let \(S_0\) include all marked switches, even those
whose symbols survive. Give \(S_0\) and its partners
\(T_0=\pi^{-1}(S_0)\) in \(2N\) bits. If the surviving first
observations on \(T_0\) have widths \(\alpha_i\), recovering the
whole tuple \(Y_{S_0}\) costs at most
\[
 b\,\mathbb E\sum_{i\in T_0}(1-\alpha_i)+\eta Nb .
\]
Indeed, each first observation leaves at most
\(2^{b(1-\alpha_i)}\) possibilities for its symbol. Complete the
first tuple and apply \eqref{eq:8}.

For the deleted entries we pay only \(p^3\) times this bound.
Use the chain rule for \(Y_{S_0}\) in index order. Every predecessor
has survived or has already been restored. The second deletion
coins are independent of the arrays, the two sets and the first
observations, so each term is needed with probability \(p^3\).

Now take the set of marked raw first readouts and its image
under \(\pi\). The original second observations are available
again. The first deletion coins are independent of these
observations and of the new sets, so the same argument in
reverse costs \(p^3\) times the corresponding bound. For a
matched pair of types \(s,t\), a deleted second symbol faces
mean surviving width \(x_s\), and a deleted first symbol faces
mean restored width \(p\). The two costs in units of \(b\) bits,
up to the stated error, sum to
\[
 p\delta_t(1-x_s)+a\delta_s(1-p)=f(x_*,y_*)-f(x_s,y_t).
\]
Only the product \(x_sy_t\) depends on the pairing after
summation. Its pairing-dependent term is \(ap\delta_s\delta_t\).
Each list of deletion rates contains every \(\delta_s\) exactly
\(n\) times. Thus the sum of the two costs falls short of the
within-type value by \((ap/2)\sum_{(s,t)}(\delta_s-\delta_t)^2\)
in these units, summing over matched positions. Each mismatch
has \(|\delta_s-\delta_t|\ge p^3/k\).
Together with \(p^3\eta Nb=O(p\Xi)\) this proves \eqref{eq:9}.

\subsection{Differences along arrows}

At a site an arrow \(s\to t\) compares the first symbol of type
\(s\) with the second of type \(t\). A representative type also
has an equality check between its own two symbols.

Only surviving raw first readouts and exposed second symbols can
nominate. Independently at each port assign unconditional probability
\(q\) to each incident arrow and \(q^3\) to the equality check,
if present. Divide by the eligibility probability on eligible ports.
This is possible since admissibility and \(\delta_s\le p^3\) give
\[
 \Delta_0q\le\min\{a(1-\delta_s),p(1-\delta_s),\kappa/2\},
 \qquad \kappa=p/2 .
\]
Every port has width one with probability at least \(\kappa\).
The first side retains the payload with probability \(\theta=4/5\),
and the second exposes a full symbol with probability
\(p(1-\delta_s)\ge p/2\).

Mutual nominations execute an arrow with probability \(z\) or an
equality check with probability \(z^3\). First consider only the arrows.
For \(s\to t\) at site \(v\), put \(i=(v,s)\), \(j=(v,t)\).
Replace \(X_i,Y_j\) by their binary sum \(X_i\oplus Y_j\).
Regard the pair \(i,\pi(i)\) as vertex \(i\). The executed arrows
\(i\to\pi^{-1}(j)\) form disjoint paths and cycles. Let
\(\alpha_i,\beta_i\) denote the widths at the first and second
ports of vertex \(i\) before comparison. Let \(C_{\rm cyc}\) count cycles,
including loops. For a path \(P\), write \(s(P),e(P)\) for its
start and end. Define
\begin{equation}\label{eq:10}
 F(\pi)=\mathbb E_{\rm flags}\left[
 C_{\rm cyc}+\sum_P(1-\beta_{s(P)})(1-\alpha_{e(P)})\right],
\end{equation}
where the sum runs over maximal path components with at least one
arrow and the expectation is over the flags for fixed \(\pi\).

In the \emph{copy model}, fix \(\pi\), draw the \(X_i\) independently
and uniformly, and set \(Y_{\pi(i)}=X_i\). The differences determine
the symbols on a component up to a common shift. On a path the
observations at the two endpoints can also reveal part or all of
this shift. Thus the mean loss is \(bF(\pi)\).

Conditioning on the data-dependent \(\pi\) need not give independent
copies. Lemma~\ref{lem:pivots} in Appendix~\ref{app:pivots} bounds
the mean loss for arrows alone by
\begin{equation}\label{eq:11}
 b\,\mathbb E F(\pi)+O(p^6\Xi+N).
\end{equation}
Indeed \(z/\kappa^2=4p^8\), \(\eta Nb=O(\Xi/p^2)\) and \(bz^4=2\).
For the joint operation we will apply \eqref{eq:B2} once to all
erasures. We first estimate \(F\) on the repaired matching and
then compute the correction for the equality checks.

Keep every pair of like types. Equally many ports of each type
remain on the two sides, so rematch the \(m\) mismatches within
types in deterministic order. Write \(\pi'\) for the repair,
\(\pi'(v,s)=(\pi'_s(v),s)\) and \(\sigma_s=(\pi'_s)^{-1}\).
An arrow \(s\to t\) at \(v\) now leads from \((v,s)\) to
\((\sigma_t(v),t)\), as in Sec.~\ref{sec:perms}.

With the same flags, only components touching a changed vertex can
differ. Each has weight at most one. Each changed vertex is incident
to an arrow with probability at most \(2\Delta_0z\) in either matching.
Summing over both gives \(|F(\pi)-F(\pi')|\le4\Delta_0zm\).

\subsection{The cost of a broken cycle}

Let \(F_{\rm id}\) be \eqref{eq:10} on one site with identity matching.
For the repaired assignment we claim
\begin{equation}\label{eq:12}
 F(\pi')\le nF_{\rm id}-\tfrac n4(z^2D_2+z^3D_3)+N\Delta_0^4z^4 .
\end{equation}
When \(D_2=D_3=0\) we also have
\(\lvert F(\pi')-nF_{\rm id}\rvert\le N\Delta_0^4z^4\).

Lift a walk in the type graph to a walk on pairs of sites and
types by applying the permutation at each target. A lifted walk
of length \(j\) visiting \(j+1\) distinct vertices contributes \(z^j(1-y_s)(1-x_t)\le z^j/5\) to the expected path sum,
where \(s,t\) are its endpoint types. Indeed its two exterior ports
are independent of its arrows. This counts maximal paths exactly.
A proper subpath or an interval in a cycle has a used exterior port
and hence weight zero.

Compare the two assignments through length three. Walks with
distinct types give the same sum. Fix one starting type on each
type cycle of length \(j=2,3\). In all there are \(nD_j\) starting
sites at which the lifted cycle fails to close, counted over these
cycles. Each failure loses \(z^j\) and creates at most \(j\)
candidate paths, one per rotation. Each path recovers at most
\(z^j/5\).

Every other new path has length three and repeats a type after two
steps at the start or end. Those two steps must fail to return to
their starting site. Counting both rotations gives \(2nD_2\)
failures, with at most \(\Delta_0\) extensions at either end.
The resulting gain is at most \(4n\Delta_0 z^3D_2\). The coefficients
left for two-cycles and triangles are therefore at least
\(3/5-4\Delta_0 z\) and \(2/5\), both greater than \(1/4\).

Each longer component has weight at most one and contains four
successive distinct arrows. There are at most \(N\Delta_0^4\) such
runs, each requiring eight independent nominations. Both expected
tails thus lie in \([0,N\Delta_0^4z^4]\). With zero defects all
short contributions agree, giving the two-sided bound.

\subsection{Testing fixed points}

We compare equality at a site with the fixed-point bit. Sums over
\(i=(v,s)\) run over sites \(v\) and representative types \(s\). Put
\(E_i=\mathbf1_{\{X_i=Y_i\}}\) and
\(\mathrm{Fix}_i=\mathbf1_{\{\sigma_s(v)=v\}}\).
A false positive has \((E_i,\mathrm{Fix}_i)=(1,0)\), and a false
negative has \((E_i,\mathrm{Fix}_i)=(0,1)\). False positives satisfy
\begin{equation}\label{eq:13}
 b\,\mathbb E\sum_i E_i(1-\mathrm{Fix}_i)=O(\Xi/p^2).
\end{equation}
Repair keeps every fixed point, so a false positive already has
\(\pi^{-1}(i)\ne i\) before repair. Draw an independent fair subset
and keep a false positive \(i\) if it lies inside and \(\pi^{-1}(i)\)
outside. Each survives with probability \(1/4\). The resulting set
\(J\) is disjoint from \(T_0=\pi^{-1}(J)\). We have
\[
 b\mathbb E|J|-\Delta-2N
 \le H(X_J\mid X_{T_0},J,T_0)\le\eta Nb .
\]
For the lower bound, describe the sets in \(2N\) bits and supply
all symbols of \(X\) outside \(J\), including \(X_{T_0}\). For the
upper bound use \(X_J=Y_J\) and apply \eqref{eq:8} to \(T_0,J\).
Since the expected size of \(J\) is a quarter of the expected
false-positive count, \eqref{eq:13} follows.

A relabelling of symbol values can cause false negatives even on
matched pairs. An executed check erases \(X_i,Y_i\) and outputs
two strings of \(b\) bits each. The first is uniform. Toss an independent
flagged coin with bias
\begin{equation}\label{eq:14}
 \gamma_s=1-x_s-y_s\ge1/12 .
\end{equation}
Indeed \(p\le1/10\) and \(x_s\le4/5+3a/2\). On success and \(E_i=0\)
the second string is independently uniform. Otherwise it is zero.
The equality bit is hidden, and the strings
are ordinary outputs. Given the data the two strings add
\(b[1+\gamma_s(1-E_i)]\) bits on average.

Apply \eqref{eq:B2} once to all comparisons. Its leading term
is the loss in the copy model for the realized matching.
To compute the change from \eqref{eq:11}, fix this matching and
use independent uniform copies. Form the differences, then erase
the checked pairs in any fixed order before adding fresh bits. If
\(\pi(i)=i\), the two ports form an isolated pair and lose \(b\) bits.
Otherwise put \(h=\pi^{-1}(i)\). In units of \(b\) the loss lies in
\[
 \bigl[2-\beta_i-\alpha_h,\,2\bigr].
\]
The upper bound counts the erased symbols. Revealing all other
observations as they were before comparison leaves exactly
\(2-\beta_i-\alpha_h\) units of uncertainty. This lower bound is
attained whenever no other operation touches either vertex.

Conditional on this check, each exterior port participates in
another operation with probability at most \(\Delta_0 z\), since
two further nominations are needed. Interference therefore has
probability at most \(2\Delta_0 z\) and costs at most two units,
for a mean excess of at most \(4\Delta_0 z\). The exterior widths
retain their original means.
After repair these give \(2-y_s-x_s=1+\gamma_s\)
at a moved point. Replacing the matching by its repair in this
calculation affects at most \(2m\) indices, since only \(m\) images
and \(m\) preimages can change.

For the actual data, conditioning on all erased symbols gives a lower
bound on the added entropy. In symbol units the mean correction to
the loss at a checked position is therefore at most
\[
 1+\gamma_s(1-\mathrm{Fix}_i)-[1+\gamma_s(1-E_i)]
 =\gamma_s(E_i-\mathrm{Fix}_i),
\]
up to the interference and repair costs above. Put
\(f_-=n^{-1}\mathbb E\sum_i\mathrm{Fix}_i(1-E_i)\).
Each check has probability \(z^3\). By \eqref{eq:13}, the correction
to the right side of \eqref{eq:11} in the joint bound is at most
\begin{equation}\label{eq:15}
 -\tfrac1{12}nbz^3 f_-+O\bigl(p^{28}\Xi+bz^3\mathbb E m+n\bigr).
\end{equation}
The false positives cost \(O(z^3\Xi/p^2)=O(p^{28}\Xi)\) and interference
costs \(O(nbz^4)=O(n)\).

For Bell inputs encoding an action we need the reverse estimate,
a lower bound on the entropy removed by the comparisons.

\begin{lemma}[Entropy of a Bell input]\label{lem:bell}
For every typed Bell input with zero defects and every admissible \(\ell\),
the mean entropy conditional on the flags through the equality checks is at most
\begin{equation}\label{eq:16}
 B_0-nb(T_{\rm del}+F_{\rm id})+N\Delta_0^4z^4b .
\end{equation}
\end{lemma}

\begin{proof}
Use the prescribed Bell pairing as \(\pi=\pi'\). At fixed flags
the state factors over pairs. For an upper bound, depolarize every
ordinary second output paired with an activated first port. No
later operation uses these outputs, so we can equally well
depolarize them at the end, which can only increase entropy.

After this change the preliminary mean entropy is exactly \(B_0\).
Each activation removes \(d\) mixed bits. Its readout adds its
width on an ordinary pair and zero on a switched pair.

To compute subsequent losses consider a switched pair. The
corrected second output lies in a fixed payload sector. If the first
mask retains the payload, its orthogonal sectors reveal the second
symbol. If it omits the payload and the port is unactivated, the
joint residual state is independent of the symbol. Bell correlations
require identical Pauli labels and the correction preserves all old
labels. On an activated port the raw or hashed readout is a function
of the symbol. Conditional on that symbol the second marginal
is uniform in its sector, so after correction it is independent
of the symbol. Thus the losses are exactly those of the copy model.

Type deletion removes \(nbT_{\rm del}\) bits and differences remove
\(bF(\pi')\). At a fixed point a check removes \(b\) bits and adds
\(b\). At a moved point it removes at least \((1+\gamma_s)b\) bits
on average. It adds at most that much, since the second string
contributes at most \(b\) bits on a successful coin toss and zero
otherwise. The checks therefore cannot increase the mean entropy.
Applying \eqref{eq:12} with zero defects gives \eqref{eq:16}.
\end{proof}

\section{From entropy to acceptance probability}\label{sec:gap}

We now include the flags in the output entropy. Rejection adds
entropy on a scale that grows with \(\ell\) but stays below the
penalty for hiding a fixed point.

Let \(D_0\) be the one-use output dimension so far, including all flags,
and let \(H_{\rm fl}\) be their entropy per use. Put
\(\tau=pbz^3=2p^{-9}\). Choose an integer
\(W=\tau(1+\lceil\log D_0\rceil)\) and put \(\xi=\tau/W\).
With probability \(\xi\) replace the entire operation at a site by
the following test. Measure the representative symbols on both sides,
run \(T\) on their equality bits and emit \(W\) independent fair bits
on rejection and \(W\) zeros on acceptance. Keep the replacement flag.
This defines the final channel \(\mathcal N=\mathcal N_{T,\ell}\).

Let \(\bar r\) be the mean rejection probability on a uniform site
under the full measurement law. The change in total entropy is
\begin{equation}\label{eq:17}
 nh_2(\xi)+n\tau\,\bar r+\varepsilon_n,\qquad |\varepsilon_n|\le n ,
\end{equation}
where \(\varepsilon_n\) accounts for the removed outputs and hidden
rejection events. The replacement flags contribute \(nh_2(\xi)\).
For a fixed replacement set the other outputs have unchanged marginal.
Removing an old output costs at most \(\log D_0\) in absolute
conditional entropy. Given the rejection events, the new strings
contribute exactly \(W\) bits per rejection even conditional on the
other outputs. Forgetting these events adds at most one bit per
replacement. The mean count is \(n\xi\) and \(\xi(1+\log D_0)\le1\).

Collect the terms independent of the action in a baseline
\(B_*=B_*(T,\ell)\) per use,
\begin{equation}\label{eq:18}
 B_*=H_{\rm fl}+h_2(\xi)+B_0/n-b(T_{\rm del}+F_{\rm id}).
\end{equation}
It is independent of \(n\). Choose an action attaining \(A_n(T)\) and
extend it to a zero-defect Bell input. At a fixed point equality is
certain. Elsewhere independent uniform labels agree with probability
\(2^{-b}\). Hence \(\bar r\le1-A_n(T)+k2^{-b}\).
By \eqref{eq:16} and \eqref{eq:17},
\begin{equation}\label{eq:19}
 h_n(\mathcal N)\le B_*+\tau(1-A_n(T))+1+k(2\Delta_0^4+1).
\end{equation}
Here \(bz^4=2\) and \(\tau 2^{-b}\le1\). The bound holds for every
\(n\) and every admissible \(\ell\).

\subsection{The converse for arbitrary entangled inputs}

The channel performs the comparisons and the test on different
branches. To bound both contributions with one matching, we use
the common law of the full arrays \(X,Y\). The observations in
each branch have the required marginals of this law. We never
condition the quantum input on a matching.

Fix \(\ell\) large enough for \eqref{eq:5} and an arbitrary pure
input. Draw \(X,Y\) and repair their matching. Only then sample a
uniform site independently. Conditional on the arrays, the repaired
permutations are fixed and the site is uniform, as required in
\eqref{eq:1}. Use the same acceptance coin on the measured and
repaired bits. The decisions can differ only at a false positive or
a false negative. A union bound over representatives and \eqref{eq:13}
give
\[
 \bar r\ge 1-A_n(T)-C_T\mathbb E(D_2+D_3)-f_-
              -O\left(\frac{\Xi}{nbp^2}\right).
\]
Write \(S_{\rm out}\) for the final entropy including the flags.
Start from \(B_0+g\) and subtract the losses in \eqref{eq:9}
and \eqref{eq:11}, including the correction \eqref{eq:15}.
By the repair estimate and \eqref{eq:12},
\[
 b\bigl(nF_{\rm id}-\mathbb E F(\pi)\bigr)
 \ge \tfrac{nb}{4}\mathbb E(z^2D_2+z^3D_3)
      -4\Delta_0bz\,\mathbb E m-O(n),
\]
where \(bz^4=2\). Add the flag entropy and the change
\eqref{eq:17}. Substituting the rejection bound and
\(g=\Xi-c_0N\), then collecting the terms in \eqref{eq:18}, gives
\begin{equation}\label{eq:20}
\begin{aligned}
 S_{\rm out}-nB_* \ \ge{}&
 n\tau(1-A_n(T)) +[1-O(p)]\Xi\\
 &+\biggl[\frac{ap^7b}{2k^2}-O(bz)\biggr]\mathbb E m\\
 &+nbz^3\bigl[\tfrac1{12}-O(p)\bigr]
       \bigl[\mathbb E(D_2+D_3)+f_-\bigr]-O(n).
\end{aligned}
\end{equation}
We check the signs in \eqref{eq:20} before minimizing. The errors
multiplying \(\Xi\) from \eqref{eq:9}, \eqref{eq:11}, \eqref{eq:15}
and the rejection estimate have orders \(p,p^6,p^{28},p^{29}\),
respectively. The last comes from \(\tau/(bp^2)=p^{29}\).
The penalty per type mismatch has order \(p^{-32}\), while repair
costs \(O(p^{-30})\). Each cycle defect costs at least \(bz^3/4\)
per site and each false negative at least \(bz^3/12\). Changing the
rejection probability can save at most \(O(\tau)=O(pbz^3)\) per
unit of either error.

Since \(p=1/\ell\), for all sufficiently large \(\ell\) the
coefficients of \(\Xi\), \(\mathbb E m\) and
\(\mathbb E(D_2+D_3)+f_-\) are nonnegative for every \(n\)
and every pure input. Dropping these terms gives a bound independent
of the input. Concavity extends it to mixed inputs.
Minimizing at fixed \(n\) and using \eqref{eq:19} gives
\begin{equation}\label{eq:21}
 h_n(\mathcal N)=B_*+\tau(1-A_n(T))+O_T(1)
 \qquad(\ell\to\infty),
\end{equation}
uniformly in \(n\). Taking the infimum over \(n\) and using
\(A(T)=\sup_n A_n(T)\), we obtain
\[
 h_\infty(\mathcal N)=B_*+\tau(1-A(T))+O_T(1).
\]

\emph{Example.}
Fix \(\nu\ge2\). Test the first \(\nu\) powers of one permutation
and accept points of exact period \(\nu\). Packing disjoint
\(\nu\)-cycles gives the optimum \(A_n(T)=\nu\lfloor n/\nu\rfloor/n\),
so \(A(T)=1\). Apply Proposition~\ref{prop:transfer} with gap at most
one. For any of the three capacities \(F\) of the resulting channel
and the corresponding block rate \(f_n\), \eqref{eq:21} gives
\[
 F-f_n=\tau\frac{n\bmod \nu}{n}+O_\nu(1)
\]
uniformly in \(n\). Increasing \(\ell\) makes the gap arbitrarily
large for all \(n<\nu\) while it stays bounded at multiples of \(\nu\).

\subsection{Why an estimator would decide halting}\label{sec:halting}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
The upper bound \eqref{eq:19} holds for every admissible \(\ell\).
The lower bound in \eqref{eq:21} need only hold eventually. We
exploit this asymmetry to avoid computing a threshold for \(\ell\).

Every choice is effective. Each Pauli is a signed permutation up to
a scalar phase, which cancels in conjugation. The payload projections
are real and diagonal in the coordinates chosen in Sec.~\ref{sec:rigidity} and the classical probabilities are rational. Thus
\(\mathcal N\) has a real rational Choi matrix. Both \(H_{\rm fl}\)
and \(F_{\rm id}\) come from one-use distributions, so we can compute
\(B_*\) to any tolerance without knowing an action size.

Suppose we can estimate \(h_\infty\) within some fixed rational
\(\varepsilon>0\). Given a machine, form its test \(T\) and run through
the admissible integers \(\ell\) in increasing order. Compute the
estimate \(x\) and approximate \(B_*+1+k(2\Delta_0^4+1)\) by \(y\)
within one bit. Stop if \(x>y+\varepsilon+1\).

If the machine halts, \(A(T)=1\), so taking the infimum in
\eqref{eq:19} precludes stopping for every admissible \(\ell\).
Otherwise \(A(T)<1\) and \(\tau\to\infty\), so \eqref{eq:21} forces
the search to stop. Running these searches in parallel would
enumerate precisely the nonhalting machines. Together with direct
simulation this would decide the halting problem.
No threshold for \(\ell\) or constant in the error term is needed.
Section~\ref{sec:effective} now proves Theorem~\ref{thm:main}.
\end{proof}

\emph{Classical capacity.}
For \(C\) alone, Pauli randomization \cite{Shor,Fukuda,FW}
gives an exact identity at every blocklength. Pad the output of
\(\mathcal N\) to the next power of two \(d_{\rm out}\). Measure
an additional input register in the computational basis, apply
the selected Pauli to the padded output and discard the index.
The resulting channel \(\mathcal M\) satisfies
\begin{equation}\label{eq:22}
 c_n(\mathcal M)=\log d_{\rm out}-h_n(\mathcal N),\qquad
 C(\mathcal M)=\log d_{\rm out}-h_\infty(\mathcal N).
\end{equation}
Every block output is a mixture of conjugates of padded block outputs
of \(\mathcal N\), so its entropy is at least \(nh_n\).
On a minimizing input the uniform Pauli ensemble has maximally mixed
mean. This attains the bound and preserves real rational Choi matrices.

\emph{Circuit descriptions.}
For \(h_\infty\) and \(C\), fixed-accuracy estimation would decide
halting even for Clifford circuits with computational basis ancillas,
Pauli measurements, discarding, rational random choices and classical
processing. Indeed the masks in \(\mathcal N_{T,\ell}\) average Pauli
conjugations. Sector readouts measure commuting Paulis and the
corrections are Paulis. Hashes, comparisons and the test act on
classical data. We can encode all classical registers in binary and
apply \eqref{eq:22} within the same class. For \(Q,P\) the sharing
construction requires a coherent dilation, which this implementation
by measurements does not provide.

For all four quantities, consider any fixed universal unitary gate
set with computable entries, allowing zero ancillas and discarding.
Pad the output isometrically. To pad the input, project onto the
original space and replace the orthogonal sector by a fixed input.
At every blocklength the preprocessing maps onto the original
state space, so it preserves \(h_n\). For communication the sender
can use the original subspace in one direction and simulate the
preprocessing locally in the other. Discarding its extra environment
can only reduce leakage. Thus padding preserves all three capacities.

Complete the padded isometry of Sec.~\ref{sec:effective} to a
computable unitary, enlarging the environment as needed. Search
over circuits and precisions in parallel for operator norm error
below \(\epsilon\) up to phase. The triangle inequality on
purifications bounds the diamond norm error by \(2\epsilon\).
By Leung and Smith \cite[Theorem~11 and Corollaries~13--15 of the preprint]{LS}
we can choose \(\epsilon\) effectively to lose at most one bit per
use. For \(h_\infty\) apply their entropy bound before minimizing
and dividing by blocklength. Thus a fixed error on circuits would
give a fixed error on real rational matrices.

\section{Certifying exponential decay}\label{sec:decay}

Fix a Stinespring isometry \(V:A\to E\otimes B\) for a channel
\(\mathcal N\) with output \(E\). Put \(\Pi=VV^*\) and
\(d_*=\min(\dim E,\dim B)\). Every nonzero bipartite projection
arises this way by identifying its range with \(A\).

For a unit vector in \(E^j\otimes B^j\), the two marginals have
the same nonzero eigenvalues, called \emph{Schmidt probabilities}.
Their number is the Schmidt rank \(\operatorname{SR}\) and their
Shannon entropy is the entanglement entropy. The least such entropy
in the range of \(\Pi^{\otimes j}\) is \(jh_j(\mathcal N)\).

How fast must the Schmidt rank grow to avoid exponentially small
overlap with this range? The threshold is \(h_\infty(\mathcal N)\).
For \(R\ge0\) bits per copy define the maximal squared overlap
\(\omega_j(R)\) and its exponential base \(\Lambda(R)\) by
\[
 \omega_j(R)=\max_{\|\phi\|=1,\ \operatorname{SR}(\phi)\le2^{\lfloor jR\rfloor}}
 \langle\phi,\Pi^{\otimes j}\phi\rangle ,
 \qquad
 \Lambda(R)=\lim_{j\to\infty}\omega_j(R)^{1/j}
        =\sup_{j\ge1}\omega_j(R)^{1/j}.
\]
Equivalently, \(\omega_j(R)\) is the \(S(k)\)-norm of \(\Pi^{\otimes j}\)
\cite[Proposition~4.5]{JK}, with \(k=\min(d_*^j,2^{\lfloor jR\rfloor})\).
Some product basis vector has nonzero projection, so \(\omega_j(R)>0\).
Tensoring trial vectors gives \(\omega_{j+k}(R)\ge \omega_j(R)\omega_k(R)\).
Fekete's lemma applied to the logarithms gives the limit. In
particular, \(\Lambda(R)\) is the least base \(\lambda\) such that
\(\omega_j(R)\le\lambda^j\) at every length.

The \emph{truncation formula} expresses \(\omega_j(R)\) as the
largest sum of the leading \(2^{\lfloor jR\rfloor}\) Schmidt
probabilities of a unit range vector, padding by zeros. Maximize
the squared inner product of a trial vector and a unit range
vector in either order. For a fixed trial vector the maximum is
its squared projection norm. For a fixed range vector and a fixed
Schmidt support on one side, it is the weight of the corresponding
marginal on that support. The leading eigenvectors maximize this
weight, and the normalized Schmidt truncation attains it.

Truncation gives one direction of the entropy criterion. For the
other we approximate the projection by a low-degree polynomial.
The degree limits the increase in Schmidt rank. To normalize the
result we need an error small relative to the projected norm.

\begin{proposition}\label{prop:decay}
Writing \(h=h_\infty(\mathcal N)\), we have
\begin{equation}\label{eq:23}
 R<h\quad\Longleftrightarrow\quad \Lambda(R)<1
 \quad\Longleftrightarrow\quad
 \exists\,\lambda\in\mathbb Q\cap(0,1)\quad
 \forall\,j\ge1,\quad \omega_j(R)\le\lambda^j .
\end{equation}
More precisely, \(\Lambda(R)\ge\min\{1,2^{R-h}\}\).
For \(d_*=1\)
the overlap is one. Otherwise put \(\zeta=d_*^2-1\).
If \(0<v\le \zeta/(\zeta+1)\) and \(R+h_2(v)+v\log \zeta\le h\), then
\[
 \Lambda(R)\le e^{-\mathcal J(v)}\le e^{-v^2},
 \qquad \mathcal J(v)=\int_0^v\ln\frac{1+x}{1-x}\,dx .
\]
\end{proposition}

\begin{proof}
\emph{An entropy bound from decay.}
Suppose \(\Lambda(R)<1\). By the truncation formula the largest
\(2^{\lfloor jR\rfloor}\) Schmidt probabilities of any unit range
vector sum to at most \(\omega_j(R)\le\Lambda(R)^j\).
Each remaining probability is at most the mean of those leading
probabilities, hence at most \(2^{-\lfloor jR\rfloor}\Lambda(R)^j\).
The tail has mass tending to one uniformly over the range vectors.
Its contribution to entropy divided by \(j\) is therefore at least
\(R-\log\Lambda(R)-o(1)\). Minimizing and taking the limit gives
\(h\ge R-\log\Lambda(R)\). This proves the lower bound on
\(\Lambda(R)\), which also holds when \(\Lambda(R)=1\).

\emph{Approximating the range projection.}
For the upper bound assume \(R+h_2(v)+v\log \zeta<h\) and, towards
a contradiction, \(\Lambda(R)>e^{-\mathcal J(v)}\).
Let \(\Pi_i\) act on pair \(i\). The projections commute, so
\(H_\Pi=\sum_{i=1}^n(I-\Pi_i)\) counts failed projections and
\(\Pi^{\otimes n}\) projects onto its zero eigenspace. Following
Beigi and Tomamichel \cite[Lemma~3]{BT}, we approximate this
projection by a polynomial in \(H_\Pi\) of degree at most
\(s=\lfloor vn\rfloor\). The residual below is equivalent to the
discrete least-squares identity of Wu and Yang \cite[Lemma~1]{WY}.

Fit the indicator of zero on \(0,\ldots,n\) by a least-squares
polynomial \(P_s\) of degree at most \(s\). For fixed \(s\) put
\(w(x)=(1,x,\ldots,x^s)^{\mathsf T}\),
\(G_t=\sum_{x=0}^{t-1}w(x)w(x)^{\mathsf T}\) and \(D_s(t)=\det G_t\).
The normal equations give the coefficient vector
\(G_{n+1}^{-1}w(0)\). The squared residual is
\[
 1-w(0)^{\mathsf T}G_{n+1}^{-1}w(0)
 =\frac{D_s(n)}{D_s(n+1)}
 =\prod_{a=0}^s\frac{n-a}{n+1+a}
 =e^{-n\mathcal J(v)+o(n)} .
\]
For the determinant ratio, the matrix determinant lemma gives
numerator \(\det(G_{n+1}-w(0)w(0)^{\mathsf T})=D_s(n)\).
Indeed, deleting zero leaves the grid \(1,\ldots,n\), and translation
acts on monomials by a unit triangular matrix.

To evaluate the ratio, regard \(D_s\) as a polynomial in \(t\).
Entry \(i,k\) of \(G_t\), for \(0\le i,k\le s\), has degree
\(i+k+1\), so the determinant has degree at most \((s+1)^2\).
For negative integral \(t\), finite differences extend the defining
sum as minus the sum from \(t\) to \(-1\). At each integer
\(|t|\le s\) the rank is therefore at most \(|t|\). Constant column
operations make at least \(s+1-|t|\) columns vanish there, giving
a root of at least that multiplicity. These multiplicities exhaust
the degree, and \(D_s(s+1)>0\). Cancelling the resulting factors
in the ratio gives the product. Taking logarithms and using Riemann
sums gives the last equality.

\emph{Normalization and Schmidt rank.}
Apply \(P_s(H_\Pi)\) and \(\Pi^{\otimes n}\) to the same optimizer
of \(\omega_n(R)\). The spectrum of \(H_\Pi\) lies on the grid,
so the squared operator error is bounded by the sum of squared
residuals there. The projection of the optimizer has squared norm
\(\omega_n(R)=\Lambda(R)^{n}e^{o(n)}\). Since
\(\Lambda(R)>e^{-\mathcal J(v)}\), the squared error is
\(o(\omega_n(R))\). After normalization the vectors therefore
differ by \(o(1)\) in norm.

Expand \(P_s(H_\Pi)\) in products of the \(I-\Pi_i\). Each product
acts on at most \(s\) pairs. On the smaller side expand each local
operator in a basis containing \(I\). Only strings
with at most \(s\) nonidentity entries occur, with \(\zeta\)
choices at each such entry. Grouping terms with the same string
gives one product operator per string. A product operator cannot
increase Schmidt rank. By subadditivity under vector addition,
the approximate vector has Schmidt rank at most
\[
 2^{nR}\sum_{i=0}^s\binom ni \zeta^i
 \le 2^{n(R+h_2(v)+v\log \zeta)} .
\]
For the inequality weight the summands by
\((v/[\zeta(1-v)])^i\). The base is at most one, so replacing
\(i\) by \(vn\) gives a lower bound on each weight. Extend the
weighted sum to \(n\) and use the binomial theorem.

The logarithm of the rank bounds the entanglement entropy of the
normalized approximate vector. Entropy continuity \cite{Audenaert}
costs \(o(n)\) on passing to the normalized range vector. Since
\(R+h_2(v)+v\log\zeta<h\), this contradicts its lower bound \(nh\).
The non-strict case follows by approaching \(v\) from below, as
\(h_2(v)+v\log\zeta\) is strictly increasing on the stated interval.
The integrand in \(\mathcal J(v)\) is at least \(2x\). For \(R<h\)
choose \(v>0\) sufficiently small. Then \(\Lambda(R)<1\) and any
rational base strictly between \(\Lambda(R)\) and one works at
every length, proving \eqref{eq:23}.
\end{proof}

At the threshold \(R=h\), \eqref{eq:23} gives \(\Lambda(R)=1\).
This concerns the exponential rate alone. For \(R>h\) the overlaps
themselves tend to one, as we show below.

At \(R=0\) a product vector in the range gives overlap one at every
length. Otherwise compactness gives \(\omega_1(0)<1\) and the
parallel repetition bound of Lancien and Winter
\cite[Theorem~3.3]{LW} gives exponential decay. Real quantifier
elimination decides whether a rational projection has a product
vector in its range.

When the rational rate varies, even listing all instances of decay
would give lower bounds on \(h_\infty\) by \eqref{eq:23}. Finite
blocks already give upper bounds.

\begin{corollary}\label{cor:cert}
The set of pairs \((\Pi,R)\) with \(\Lambda(R)<1\), where \(\Pi\) is
a nonzero real rational projection with specified bipartite dimensions
and \(R\) is a nonnegative rational rate, is not computably enumerable.
Equivalently, there is no sound and
complete effectively enumerable system of finite certificates for
exponential decay. The same holds for the condition
\(\Lambda(R)\le\lambda_0\) for any fixed rational \(\lambda_0\in(0,1)\).
The least possible uniform additive error in estimating \(\Lambda(R)\)
is \(1/2\).
\end{corollary}

\begin{proof}
Given a real rational Choi matrix, construct the real rational
range projection of Sec.~\ref{sec:effective}. Suppose we can
enumerate exactly the pairs with \(\Lambda(R)<1\). For this projection
take the running maximum of the listed rates, starting at zero.
By \eqref{eq:23}
these lower bounds approach \(h_\infty\). Finite nets and entropy
continuity give converging upper bounds from finite blocks. Waiting
until the two bounds differ by less than a prescribed tolerance
would compute \(h_\infty\), contradicting Theorem~\ref{thm:main}.

In fact, it suffices to certify every \(R<h_\infty\) and never
certify a rate with \(\omega_j(R)\to1\). To see why, fix \(R>h_\infty\)
and repeat a block of smaller entropy rate. Its typical Schmidt
strings carry probability tending to one and their number grows at
a rate strictly below \(R\). The unused remainder has bounded length,
so it contributes only a constant factor to the rank. Truncating
to the typical strings thus gives \(\omega_j(R)\to1\).

\emph{A prescribed base.}
For \((\Pi^{\otimes m},mR)\) the overlap at length \(j\) is
\(\omega_{mj}(R)\), so the least base is \(\Lambda(R)^m\).
Some \(m\) gives a base at most \(\lambda_0\) exactly when
\(\Lambda(R)<1\). Searching in parallel over \(m\) would therefore
enumerate the original decay instances.

\emph{Uniform accuracy.}
Suppose \(x_m\) estimates \(\Lambda(R)^m\) to rational accuracy
\(\varepsilon<1/2\). If \(\Lambda(R)=1\), the test
\(x_m<1-\varepsilon\) always fails. If \(\Lambda(R)<1\), it succeeds
as soon as \(\Lambda(R)^m<1-2\varepsilon\). This again would
enumerate the decay instances. The constant estimate \(1/2\)
achieves error at most \(1/2\).
\end{proof}

\subsection{A matrix certificate for all blocklengths}

A single matrix can still certify decay in particular cases.
Write \(W\succeq\Pi\) when \(W-\Pi\) is positive semidefinite.
Let \(\Gamma\) denote partial transpose on the second factor in
a fixed basis and \(\|\cdot\|_p\) the Schatten norm, the
\(p\)-norm of the singular values (the operator norm at
\(p=\infty\)). For \(W\succeq\Pi\) and
\(2\le p\le\infty\),
\begin{equation}\label{eq:24}
 \omega_j(R)\le 2^{(1-2/p)\lfloor jR\rfloor}\|W^\Gamma\|_p^j,
 \qquad
 \Lambda(R)\le 2^{(1-2/p)R}\|W^\Gamma\|_p .
\end{equation}
First use \(W^{\otimes j}\succeq\Pi^{\otimes j}\) to bound the
expectation on a unit trial vector \(\phi\). In the resulting
trace pairing partially transpose both factors and apply
H\"older's inequality with \(1/q+1/p=1\). The norm of the first
factor is \(\|W^\Gamma\|_p^j\) by multiplicativity.
If \(s_i\) are the square roots of the Schmidt probabilities of
\(\phi\), the singular values of the second factor are the products
\(s_i s_k\), up to zeros. Hence
\(\|(|\phi\rangle\langle\phi|)^\Gamma\|_q
=(\sum_i s_i^q)^{2/q}\le\operatorname{SR}(\phi)^{1-2/p}\),
using \(\sum_i s_i^2=1\). This proves the finite-length bound.
Taking \(j\)th roots gives the bound on \(\Lambda(R)\).
Consequently any \(W,p\) for which the second bound in
\eqref{eq:24} is strictly below one certifies decay at every
blocklength. For rational \(W,R\) and rational \(p\) or \(p=\infty\),
the test uses only real algebraic comparisons.

At \(p=\infty\) minimizing the norm gives the support-projection
semidefinite program of Wang and Duan \cite[Eqs.~(9)--(11)]{WD}.
For the swap \(F\) on two qutrits take \(\Pi=(I-F)/2\).
Although \(\|\Pi^\Gamma\|_\infty=1\), the choice \(W=\Pi+(I-\Pi)/5\)
gives \(W^\Gamma=(3/5)(I-2\Phi_3)\) with \(\Phi_3\) the normalized
maximally entangled projector. Thus \(\omega_j(1/2)\le(3\sqrt2/5)^j\le(17/20)^j\).

A finite \(p\) can succeed when no choice of \(W\) works at
\(p=\infty\). For the projector on
\((4|00\rangle+3|11\rangle)/5\), testing on \(|00\rangle\) gives
\(\|W^\Gamma\|_\infty\ge16/25\) for every feasible \(W\).
At \(R=3/4\) the infinite norm therefore gives no decay, whereas
\(p=4\), \(W=\Pi\) gives \(2^{3/8}\sqrt{337}/25<24/25\).

For rational data and a prescribed rational base in \((0,1)\),
real quantifier elimination at successive lengths enumerates
violations. Corollary~\ref{cor:cert} rules out a corresponding
enumeration of valid bounds.

\subsection{The exponent and R\'enyi entropies}

We express \(\log\Lambda(R)\) in terms of moments. Let \(a\)
range over the decreasing lists of Schmidt probabilities of
unit vectors in the range of \(\Pi^{\otimes n}\). Write
\(\|a\|_s\) for the vector \(s\)-norm. For \(0\le u\le1\) put
\[
 A(u)=\lim_{n\to\infty}\frac1n\log\max_a\|a\|_{1/u},
 \qquad 1/0=\infty .
\]
Products give the limit by superadditivity. Writing \(f(R)=\log\Lambda(R)\),
we claim
\[
 f(R)=\min_{0\le u\le1}\big\{(1-u)R+A(u)\big\}.
\]
For a probability vector in decreasing order, the mean of the first
\(k\) entries is nonincreasing in \(k\). By the truncation formula,
for \(r\ge R\),
\(1\le \omega_n(r)/\omega_n(R)\le 2^{\lfloor nr\rfloor-\lfloor nR\rfloor}\).
Thus \(f\) is nondecreasing and 1-Lipschitz. Tensoring two
length-\(n\) optimizers at different rates gives a trial vector at
the mean rate for length \(2n\). In the limit this gives midpoint
concavity, hence concavity by continuity.

For fixed \(u\), the least intercept of a line of slope \(1-u\)
above \(f\) is \(A_*(u)=\sup_{r\ge0}[f(r)-(1-u)r]\).
H\"older's inequality on the leading Schmidt probabilities gives
\(A_*(u)\le A(u)\). For the reverse bound choose the largest power
of two at most \(i\), putting \(r=\lfloor\log i\rfloor/n\).
Since \(i/2<2^{nr}\le i\), we have
\[
 2^{nr}a_i\le \omega_n(r)\le 2^{nf(r)},\qquad
 a_i\le 2^{nA_*(u)}(2/i)^u .
\]
For \(u>0\), the harmonic sum over at most \(d_*^n\) entries
contributes at most a factor \([2(1+n\ln d_*)]^u\) to the
\(1/u\)-norm. At \(u=0\) take the maximum. In both cases taking
logarithms and dividing by \(n\) gives \(A(u)=A_*(u)\) in the
limit. Concavity gives a supporting line at every \(R>0\), with
slope in \([0,1]\) by monotonicity and the Lipschitz bound. At
\(R=0\) use slope one. These lines attain the claimed minimum.

When \(\Pi\) has rank one the problem reduces to fixed-length source
coding for the Schmidt probabilities \(a\) \cite{Hayashi}.
Here \(A(u)=\log\|a\|_{1/u}\). Since
\(\|\Pi^\Gamma\|_{2/u}=\|a\|_{1/u}\), optimizing \eqref{eq:24}
over \(p=2/u\) with \(W=\Pi\) gives the exact base.

\emph{R\'enyi entropies.}
The moment formula also controls convergence as the order decreases
to one.
For \(t>1\) put \(\delta=1-1/t\). Then
\(h^{(t)}=-A(1/t)/\delta\) is the regularized minimum output
R\'enyi entropy of order \(t\). Indeed the entropy of a spectrum \(a\)
is \(-\log\|a\|_t/\delta\), and minimizing over pure inputs suffices
by convexity of the Schatten norm. For \(d_*\ge2\) we obtain
\[
 0\le h-h^{(t)}
 \le\log(1+\delta)+\frac{\delta\ln^2(\zeta/\delta)}{4\ln2}.
\]
The identity \(A(1/t)=A_*(1/t)\) gives
\(h-h^{(t)}=\sup_{r\ge0}[h-r+f(r)/\delta]\).
By \eqref{eq:23}, \(f(r)=0\) for \(r\ge h\), so the term at \(r=h\)
is zero and larger rates cannot improve it. For \(0\le r<h\)
choose \(v\in(0,\zeta/(\zeta+1)]\) with
\(h-r=h_2(v)+v\log \zeta\). Such a \(v\) exists since the right
side ranges from zero to \(2\log d_*\) and \(h\le\log d_*\).
Proposition~\ref{prop:decay} gives \(f(r)\le-v^2/\ln2\).
Split \(\log\zeta=\log\delta+\log(\zeta/\delta)\).
Completing the square gives
\(v\ln(\zeta/\delta)-v^2/\delta\le\delta\ln^2(\zeta/\delta)/4\),
and maximizing the remaining binary entropy expression gives
\(h_2(v)+v\log\delta\le\log(1+\delta)\).

A fixed-accuracy estimator for \(h^{(t)}\) with rational \(t>1\)
as input would therefore estimate \(h\) to fixed accuracy. We can
choose \(t\) effectively so that the displayed bound is below one
bit. Can we estimate \(h^{(t)}\) uniformly over rational channels
when the rational order \(t>1\) is fixed?

\subsection{Decoding above capacity}

The classical strong converse exponent at rate \(r\) is the limit
of \(-1/n\) times the logarithm of the optimal average decoding
success probability for \(\lceil2^{nr}\rceil\) equiprobable messages.
For the channel \(\mathcal M\) of \eqref{eq:22} it equals
\(-\log\Lambda(R)\) at rate \(\log d_{\rm out}-R\), where
\(0\le R\le\log d_{\rm out}\). For the general formula see Cheng
and Tomamichel \cite[Theorem~5]{CT}.

Here we compare the probabilities at every blocklength. Put
\(K_n=2^{\lfloor nR\rfloor}\) and \(M_n=d_{\rm out}^n/K_n\),
an integer since \(d_{\rm out}\) is a power of two. For \(M_n\)
equiprobable messages the optimal average success probability
\(s_n\) satisfies
\[
 \tfrac12 \omega_n(R)\le s_n\le 2\omega_n(R).
\]
For the upper bound, split each output \(\sigma\) at its largest
\(K_n\) eigenvalues. Their sum is at most \(\omega_n(R)\) by the
truncation formula and convexity under mixing of Pauli conjugates.
The tail has operator norm at most \(\omega_n(R)/K_n\).
Bounding a decoding effect \(0\preceq E\preceq I\) by the identity
on the leading part and using the norm bound on the tail gives
\(\operatorname{Tr}(E\sigma)\le \omega_n(R)(1+\operatorname{Tr}E/K_n)\).
Average over messages. The effects sum to the identity, so their
mean trace is \(d_{\rm out}^n/M_n=K_n\).

For the lower bound take a padded output of \(\mathcal N^{\otimes n}\)
attaining the optimal sum. For each message \(i\), conjugate the
output and a fixed projection onto its \(K_n\) leading eigenvectors
by the same uniform Pauli, chosen independently across messages.
Write \(P_i\) for the resulting projection and put \(W=\sum_i P_i\).
Use decoding effects \(W^{-1/2}P_iW^{-1/2}\) on the support of
\(W\) and complete the measurement arbitrarily. For each chosen
eigenvector \(v\) of message \(i\), \(P_i\) contains the projection
onto \(v\). Success on \(v\) is therefore at least
\[
 |\langle v,W^{-1/2}v\rangle|^2\ge 1/\langle v,Wv\rangle .
\]
The inequality is Jensen's inequality for \(x^{-1/2}\) on the
support of \(W\). Condition on the Pauli for message \(i\), so
\(v\) is fixed. Since \(\mathbb E P_j=(K_n/d_{\rm out}^n)I\)
for \(j\ne i\), Jensen's inequality for the reciprocal gives mean
success on \(v\) at least \(1/(1+(M_n-1)K_n/d_{\rm out}^n)\ge1/2\).
Summing with the leading eigenvalue weights and averaging over
messages proves the lower bound for some code.

The prescribed message count \(m_n=\lceil 2^{n(\log d_{\rm out}-R)}\rceil\)
satisfies \(m_n\le M_n<2m_n\). Keeping the best \(m_n\) messages
can only increase average success. Conversely, adding \(M_n-m_n\)
messages with zero decoding effects retains a fraction \(m_n/M_n\)
of the success probability. The two counts therefore give the
same exponent.

\begin{corollary}\label{cor:exponent}
No algorithm estimates the classical strong converse exponent to
any fixed positive additive accuracy on real rational channels and
rational rates, even with the promise that the rate exceeds capacity.
\end{corollary}

\begin{proof}
We show how to approach capacity from above using only queries
strictly above it. Write \(E(\mathcal M,r)\) for the exponent.
For the channels in \eqref{eq:22}, put \(D=\log d_{\rm out}\).
For \(C(\mathcal M)<r\le D\), substitution of \(R=D-r\) into
Proposition~\ref{prop:decay} gives
\[
 0<E(\mathcal M,r)=-\log\Lambda(D-r)\le r-C(\mathcal M).
\]
This function of \(r\) is continuous by the Lipschitz bound on
\(f\). Grouping \(m\) uses into one gives
\[
 E(\mathcal M^{\otimes m},mr)=mE(\mathcal M,r).
\]
Indeed the message counts agree at lengths \(n\) and \(mn\),
respectively, and the limit exists. The capacity scales by the
same factor, so a fixed-accuracy oracle gives arbitrary precision
without leaving the promise.

To start strictly above capacity, append an independent maximally
mixed qubit to the output of \(\mathcal N\) before applying
\eqref{eq:22}. This increases both \(D\) and \(h_\infty\) by one and leaves their
difference \(C(\mathcal M)\) unchanged. Start at the new \(r=D\).
Using successively finer estimates, find a rational \(u\) strictly
between \(E(\mathcal M,r)/4\) and \(E(\mathcal M,r)/2\) and replace
\(r\) by \(r-u\). Since \(u<(r-C(\mathcal M))/2\), the next query
also lies strictly above capacity.
If their limit exceeded capacity, continuity and positivity there
would bound the decrements away from zero. Hence these upper bounds
converge to capacity. Together with finite-block lower bounds they
compute it, and \eqref{eq:22} recovers the original \(h_\infty\).
This contradicts Theorem~\ref{thm:main}.
\end{proof}

\section{Detecting positive capacity}\label{sec:positive}

For \(C\), positivity is decidable by linear algebra. Two distinct
outputs give positive Holevo information with equal priors.
If all outputs coincide, the channel replaces every input by a
fixed state. For \(Q\) and \(P\), the reduction in this paper
always gives positive capacities. Indeed, the channels of
Proposition~\ref{prop:transfer} satisfy
\(q_1(\mathcal M_L)\ge(m-2)b-h_1(\mathcal N)\ge(m-3)b>0\)
whether or not the machine halts.

A separate reduction \cite[Theorem~1]{WangPositive} proves that
both positivity problems are undecidable even for real rational
Choi matrices. We derive a consequence for transmitting one
qubit or one private bit at fixed accuracy.

Fix a binary encoding of real rational Choi matrices including
both dimensions. Let \(|\mathcal N|\) denote the description
length. At blocklength \(n\) consider two tests.
\begin{itemize}
\item For \(Q\), transmit half of a Bell pair. Can an encoder and
decoder make the expectation of the original Bell projector in
the decoded state at least \(0.99\)?
\item For \(P\), can the receiver distinguish two equiprobable
inputs with average error at most \(0.01\) while the corresponding
environment states \(\rho_0,\rho_1\) satisfy \(\tfrac12\|\rho_0-\rho_1\|_1\le0.01\)?
\end{itemize}

\begin{proposition}\label{prop:positive}
For each of \(Q,P\), the corresponding test is decidable at fixed
blocklength and succeeds at some length exactly when the capacity
is positive. Positivity on real rational channels is decidable if
and only if a total computable function of \(|\mathcal N|\) bounds
the first successful length on every positive instance.
\end{proposition}

\begin{proof}
At fixed \(n\), use Choi matrices for the encoder and decoder,
or two density matrices and a binary measurement for the private
test. Section~\ref{sec:effective} supplies a rational complement.
A trace norm bound on a Hermitian matrix \(H\) is expressed by
\(H=H_+-H_-\) with \(H_\pm\succeq0\) and the same bound on
\(\operatorname{Tr}(H_++H_-)\). All constraints are polynomial
in real and imaginary parts. Real quantifier elimination decides
feasibility, including equality at the thresholds.

\emph{The qubit test.}
For \(Q>0\), restrict a code of high minimum pure-state fidelity
\cite[Eq.~(51)]{Devetak} to a qubit, mapping any decoded output
outside that subspace back into it. For a qubit channel with
Kraus operators \(A_i\), the overlap in the test is
\(F_e=\tfrac14\sum_i|\operatorname{Tr}A_i|^2\).
Averaging \(\sum_i|\langle v,A_i v\rangle|^2\) over the six Pauli
eigenstates gives \((2F_e+1)/3\) by expansion in the Pauli basis.
Thus \(F_e\) can approach one.

Conversely, let \(\rho_{RB}\) be the decoded state of the reference
qubit \(R\) and the receiver's qubit \(B\). Write \(D(\cdot\Vert\cdot)\) for
relative entropy. The Bell projector has expectation \(F_e\) on \(\rho_{RB}\)
and \(1/4\) on \((I_R/2)\otimes\rho_B\). Measuring this projector
and using data processing gives
\[
 1+S(B)-S(RB)
 =D\bigl(\rho_{RB}\Vert (I_R/2)\otimes\rho_B\bigr)
 \ge 2-h_2(F_e)-(1-F_e)\log 3 .
\]
For \(F_e\ge0.99\) the right side exceeds one. Thus the effective
qubit channel has positive coherent information on the maximally
mixed input. Simulating each use with \(n\) uses of \(\mathcal N\) gives
\(Q(\mathcal N)>0\).

\emph{The private-bit test.}
For \(P>0\), take private codes of positive rate with vanishing
mean error and leakage. The leakage is the mean relative entropy
of the environment states from their average. By Pinsker's
inequality their mean trace distance from that average tends to
zero. Thus a fraction tending to one of the messages have error
at most \(0.01\) and trace distance at most \(0.005\) from the
average. Choose two such messages and apply the triangle inequality.

Conversely, a successful private test gives the receiver at least
\(1-h_2(0.01)\) bits about the input bit \(X\), by conditioning on
the decoding error. Let \(t=\tfrac12\|\rho_0-\rho_1\|_1\) and put
\[
 K=\tfrac12(\rho_0+\rho_1+|\rho_0-\rho_1|),\qquad
 \sigma=K/(1+t).
\]
Since \(|\rho_0-\rho_1|\succeq\pm(\rho_0-\rho_1)\), we have
\(K\succeq\rho_x\) for both inputs. Also \(\operatorname{Tr}K=1+t\).
The states \(\rho_x\oplus 0\) and
\((\rho_x\oplus(K-\rho_x))/(1+t)\) have relative entropy
\(\log(1+t)\), as only the first block contributes. Discarding
the block label gives
\(D(\rho_x\Vert\sigma)\le\log(1+t)\) by data processing.
Averaging, with \(\bar\rho=(\rho_0+\rho_1)/2\), gives
\[
 I(X:Z^n)+D(\bar\rho\Vert\sigma)
 =\tfrac12\sum_{x=0}^1 D(\rho_x\Vert\sigma)
 \le\log(1+t)<1-h_2(0.01).
\]
Hence the private information is positive.

\emph{The first successful length.}
Given a computable bound, run the corresponding test at every
length up to that bound. Conversely, with a decider, list all
valid descriptions of at most the given length and retain
those of positive capacity.
Search for each first success and take their maximum, or zero
for the empty list.
\end{proof}

\begin{consequence}[Delay of both transmission tests]
Let \(L\) be any total computable rule that assigns a positive
integer to each real rational channel description. For every
rational \(\varepsilon>0\) there is such a channel \(\mathcal N\) with
\[
 0<Q(\mathcal N)\le P(\mathcal N)\le\varepsilon
\]
for which neither test succeeds at any \(1\le n\le L(\mathcal N)\).
Throughout this range \(q_n(\mathcal N)=p_n(\mathcal N)=0\).
\end{consequence}

\begin{proof}
Fix \(L\) and \(\varepsilon\). The reduction in
Ref.~\cite[Theorem~1 and Corollary~5]{WangPositive} maps each machine
to a channel with \(P\le\varepsilon\) and \(q_n=p_n=0\) through
the cutoff \(L(\mathcal N)\). Both capacities are positive if the
machine halts and zero otherwise.

Run both tests through the cutoff and accept if either succeeds.
By Proposition~\ref{prop:positive} this procedure terminates and
rejects every nonhalting machine. It must also reject some halting
machine, since otherwise it would decide halting. Its channel has
all the required properties.
\end{proof}

\section*{AI Usage Statement}
The author used GPT-6.3-Astra and OpenAI Codex to help develop and
check the proofs, prepare the manuscript and verify the references.

\appendix

\section{Sampling and adaptive matching}\label{app:sampling}

The passage from \eqref{eq:7} to \eqref{eq:8} is classical.
Independent samples must yield a matching valid even for
sets chosen after seeing both arrays.

\begin{lemma}\label{lem:sampling}
Let \(X,Y\) be two arrays of \(N\) symbols in \(\mathbb F_2^b\), with \(b\) even.
Write \(X_T,Y_T\) for subtuples in increasing index order.
Independently at each position, \(M\) records the symbol of \(X\) with probability
\(a\), its image under a uniform surjective linear map to \(b/2\) bits
with probability \(u>0\),
and nothing otherwise. Put \(\mu=a+u/2\). Sample \(Y\) on a Bernoulli-\(p\) set
\(S\), \(0<p<1\). All choices are independent of each other and of the data. Test
entropies condition on the independent sampling choices, including
the maps, and average over them. Conditioning on data-dependent sets
will always be explicit.

Suppose \(d_X=Nb-H(X)\), \(d_Y=Nb-H(Y)\) and \(p\mu Nb-\mathbb E[b|S|-H(Y_S\mid
M)]\) are at most \(\mathcal E\), where \(\mathcal E\ge N\). Put \(\mathcal E_*=\mathcal E/[u\min(p,1-p)]\).
There is a permutation \(\pi=\pi(X,Y)\) such that for every random
\(S_0\subseteq[N]\) and \(T_0=\pi^{-1}(S_0)\),
\begin{equation}\label{eq:A1}
 H(X_{T_0}\mid Y_{S_0},T_0,S_0)+H(Y_{S_0}\mid X_{T_0},T_0,S_0)=O(\mathcal E_*).
\end{equation}
The constant is absolute. The set \(S_0\) may depend on both arrays and on
auxiliary classical randomness.
\end{lemma}

\begin{proof}
Temporarily reveal a random part of \(X\). Given this information
and a sample of \(Y\), the remaining \(X\) symbols will have
negative log probabilities close to zero or \(b\) on average,
as quantified in \eqref{eq:A3}.
We vary the sample to identify a partner for each symbol, then
remove the extra information. We need the prediction bound for
data-dependent sets even to show that few partners coincide.

\emph{Reading the hashes first.}
Vary the Bernoulli sampling rate of \(S\) to \(v\in[0,1]\) and
put \(Z=Y_S\). Preassign independent hashes \(h_i\) everywhere and
write \(U=(U_i)_{i\in[N]}\), where \(U_i=h_i(X_i)\). As throughout,
we condition on the maps and sample sets and average over them.
Let \(B\) be the set of nonempty readouts and \(R\subseteq B\) the raw
ones. Since \(M\) is equivalent to \((U_B,X_R)\),
\[
 \begin{aligned}
 H(M\mid Z)&\ge H(U_B\mid Z)+H(X_R\mid U,Z)\\
 &\ge(a+u)H(U\mid Z)+aH(X\mid U,Z)
 =aH(X\mid Z)+uH(U\mid Z).
 \end{aligned}
\]
The first inequality conditions on even the unobserved hashes
when estimating the raw symbols. For the second, apply the chord
bound of Sec.~\ref{sec:rigidity} separately to \(B\) and \(R\).
Although nested, each is a Bernoulli sample independent of the data.
For an independent uniform subset \(A\), we also have
\[
 H(U\mid Z)\ge H(X_A\mid Z)\ge\tfrac12H(X\mid Z).
\]
For the first inequality, split a uniform invertible linear transform
of one symbol into two halves. Each half has the hash law, and
together they determine the symbol. Conditional on the other
observations, subadditivity bounds the mean entropy of a half
from below by half the symbol entropy. We may therefore replace
one hash at a time by a fair choice of the full symbol or nothing.
This gives \(X_A\). The second inequality is the chord bound.

By the same chord argument, \(H(M,Y_S)\) is concave in \(v\).
The function \(F(v)=H(M,Y_S)-(\mu+v-\mu v)Nb+\mathcal E\) satisfies
\[
 \begin{aligned}
 F(v)\ge{}&u[H(U\mid Z)-\tfrac12H(X\mid Z)]\\
 &+\mu[H(X,Z)-Nb+\mathcal E]+(1-\mu)[H(Z)-vNb+\mathcal E].
 \end{aligned}
\]
All three terms are nonnegative. For the first use the hash
estimate, and for the others use \(H(X,Z)\ge H(X)\) and
\(H(Z)\ge vNb-d_Y\), the latter by supplying the missing symbols.
At \(v=p\) the hypothesis and \(H(M)\le\mu Nb\) give
\(F(p)\le2\mathcal E\). To bound \(F(v)\), apply concavity at
\(p\) on the segment from \(v\) to \(1\) if \(v\le p\), or to
\(0\) if \(v>p\). The weight of \(v\) is at least \(\min(p,1-p)\).
Thus \(F(v)\le2\mathcal E/\min(p,1-p)=2u\mathcal E_*\).
Since \(\mu\ge u/2\) and \(vNb-\mathcal E\le H(Z)\le vNb\), we obtain
\[
 \begin{aligned}
 H(X\mid Z)&=(1-v)Nb+O(\mathcal E_*),\\
 \tfrac12 H(X\mid Z)&\le H(X_A\mid Z)\le H(U\mid Z)
 \le \tfrac12 H(X\mid Z)+2\mathcal E_* .
 \end{aligned}
\]
Using \(H(X_A)=Nb/2+O(\mathcal E)\) and symmetry between \(A,A^c\) gives
\begin{equation}\label{eq:A2}
 H(Y_S\mid X_A)=vNb/2+O(\mathcal E_*),\qquad
 I(X_A:X_{A^c}\mid Y_S)=O(\mathcal E_*).
\end{equation}

\emph{Which symbols are predicted?}
Put \(W=(X_A,Z)\). If \(i\in A\), then \(X_i\) is already known.
For \(i\notin A\), pair \(A\) with \(A\cup\{i\}\), which has the
same probability. This gives
\[
 H(X\mid W)\le\sum_i H(X_i\mid W)
 =\mathbb E_A\sum_{i\in A}H(X_i\mid X_{A\setminus\{i\}},Z)
 \le H(X_A\mid Z),
\]
where the last step conditions each summand on all other sampled
symbols instead of just its predecessors. Also
\(H(X_A\mid U,Z)\le H(X_A\mid Z)-H(U_A\mid Z)\le\tfrac12H(X_A\mid Z)\)
by the same hash argument. Since \(H(X\mid U,W)=H(X\mid Z)-
H(U\mid Z)-H(X_A\mid U,Z)\), we have
\[
 \begin{aligned}
 0&\le\sum_i[H(U_i\mid W)-\tfrac12 H(X_i\mid W)]\\
 &=\tfrac12\sum_i H(X_i\mid W)-\sum_i H(X_i\mid U_i,W)\\
 &\le \tfrac12 H(X_A\mid Z)-H(X\mid U,W)\\
 &\le H(X_A\mid Z)+H(U\mid Z)-H(X\mid Z)=O(\mathcal E_*).
 \end{aligned}
\]

For \(i\notin A\) let \(\ell_i(S)\) be the negative log probability of the
realized \(X_i\) given \(A,X_A,S,Y_S\), and set \(f_i(S)=\mathbf1_{\{\ell_i(S)\le
b/2\}}\). We call \(f_i(S)=1\) a hit. We claim
\begin{equation}\label{eq:A3}
 \mathbb E\sum_{i\notin A}|\ell_i(S)-b(1-f_i(S))|=O(\mathcal E_*),\qquad
 \mathbb E\sum_{i\notin A} f_i(S)=vN/2+O(\mathcal E_*/b).
\end{equation}
We use the universal hashing bound \cite{CW}.
For a symbol of conditional probability \(2^{-\ell}\), the expected mass of its
hash bin is at most \(2^{-\ell}+2^{-b/2}\), since a nonzero difference lies in the
kernel with probability \((2^{b/2}-1)/(2^b-1)\). Jensen's inequality gives mean
hash entropy at least \(\mathbb E\min(\ell,b/2)-1\). The distance of \(\ell\) to
\(\{0,b\}\) is \(2\min(\ell,b/2)-\ell+2(\ell-b)_+\), and \(\Pr(\ell>b+x)\le
2^{-x}\) for \(x\ge0\) by the alphabet size. Summing and using the
preceding hash estimate and \(N\le \mathcal E_*\) proves the first bound.
The expected sum of the \(\ell_i\) lies between \(H(X\mid W)\) and
\(H(X_A\mid Z)\), both \((1-v)Nb/2+O(\mathcal E_*)\), giving the second.

\emph{Identifying one position.}
For any random variables \(U,V,V',W\), the chain rule gives
\begin{equation}\label{eq:A4}
 H(U\mid W)\le I(V:V'\mid W)+H(U\mid W,V)+H(U\mid W,V').
\end{equation}
We use \eqref{eq:A4} to show that disjoint samples rarely predict
the same symbol. Independently assign each position to \(S,T\) or
neither with fixed probabilities, independently of the data and
\(A\). Put \(J=\{i\notin A:f_i(S)=f_i(T)=1\}\) and
\(W=(A,X_A,S,T)\). Applying \eqref{eq:A2} to both samples and
their union cancels the leading terms, so
\(I(Y_S:Y_T\mid W)=O(\mathcal E_*)\).

Given \(W,Y_S\), specify \(J\) in \(N\) bits and predict \(X_J\)
using the product of the conditional laws defining \(\ell_i(S)\).
These laws need not be the true laws after selection. Nonnegativity
of relative entropy still bounds the conditional entropy by their
expected log loss. Since \(J\) contains only hits,
\eqref{eq:A3} gives \(H(J,X_J\mid W,Y_S)=O(\mathcal E_*)\).
The same bound holds for \(T\). Applying \eqref{eq:A4} gives
\[
 b\mathbb E|J|-d_X\le H(J,X_J\mid W)=O(\mathcal E_*),
\]
where the lower bound follows by supplying the remaining symbols of \(X\).

Draw independent uniform subsets \(S,R_0,R_1\) and partition
the positions into their eight membership cells. Each cell is
a Bernoulli sample of rate \(1/8\). For a given sample the
conditional law defining a hit is independent of the sampling
rate. By \eqref{eq:A3} the expected total hit count over the
cells is \(N/2+O(\mathcal E_*/b)\). Since \(\mathbb E|A^c|=N/2\),
the bound on double hits also bounds the expected number of
indices with no hit. Thus exactly one cell is hit except at
\(O(\mathcal E_*/b)\) indices \(i\notin A\) in expectation.

Apply the same argument to each union of cells and its
complement. A hit on the side disjoint from the unique hit
cell would be a double hit. A union bound over the fixed
number of partitions therefore gives the following rule,
with the same order of error. A union is hit exactly when
it contains the hit cell. In particular, for \(f=f_i\) and
\(V=(S\cap R_1)\cup(S^c\cap R_0)\),
\[
 f(V)=f(R_{f(S)}),\qquad f(S^c)=1-f(S)
\]
outside these exceptions. Fix \(X,Y,A,i\) with \(i\notin A\)
and let \(e,c\) be the respective failure probabilities over the
three subsets. We show that \(f\) disagrees with some membership
bit with probability at most \(2e+c\).

Put \(D(S)=S\) if \(f(S)=1\) and \(D(S)=S^c\) otherwise.
Given \(S\), the uniform sets \(V,R_{f(S)}\) agree on \(D(S)\)
and are independent off it. Write \(g=(-1)^f\) in the orthonormal
basis \(\chi_B(T)=(-1)^{|B\cap T|}\), \(B\subseteq[N]\), with
coefficients \(\widehat g(B)\). Averaging over the independent
bits removes every character using a bit outside \(D(S)\).
On the shared bits orthogonality pairs equal characters. Thus
\[
 1-2e=\mathbb E[g(V)g(R_{f(S)})]
 =\sum_B\widehat g(B)^2\Pr\{B\subseteq D(S)\}.
\]
Let \(d\) be the smallest probability of disagreement between
\(f(S)\) and a membership bit. For each nonempty \(B\), choose
\(j\in B\). Disagreement with bit \(j\) implies \(B\not\subseteq D(S)\).
Subtracting the identity above from \(\sum_B\widehat g(B)^2=1\)
therefore gives \(2e\ge d(1-\widehat g(\varnothing)^2)\).
Since \(d\le1\),
\[
 \min_j\Pr\{f(S)\ne\mathbf1_{\{j\in S\}}\}
 \le 2e+\widehat g(\varnothing)^2\le 2e+c .
\]
The last step uses
\(|\widehat g(\varnothing)|=|\mathbb E[g(S)+g(S^c)]|/2\le c\).

Choose a minimizing \(j_A(i)\) with deterministic tie breaking.
Summing over \(i\notin A\) and averaging over the data and \(A\)
shows that for uniform \(S\) the set \(J_A=\{i\notin A:j_A(i)\in S\}\)
differs from the hit set at \(O(\mathcal E_*/b)\) positions in expectation.

\emph{Removing the revealed symbols.}
Given \(Y_S,S,A,X_A\), supply \(J_A\) and the exceptional indices
where it contains an \(i\) with \(f_i(S)=0\). Give their symbols in
full and predict the rest as before, for a total cost \(O(\mathcal E_*)\).
Discarding \(X_A\) costs at most
\[
 I(X_{J_A}:X_A\mid Y_S,S,A)
 \le H(J_A)+I(X_{A^c}:X_A\mid Y_S,S,A)=O(\mathcal E_*)
\]
by \eqref{eq:A2}, since \(J_A\subseteq A^c\).

Use \(j_A\) on \(A^c\) and \(j_{A^c}\) on \(A\) to define a map
\(j:[N]\to[N]\), allowing collisions. Combining the two tuples
costs at most \(2N\) more bits for their index sets. Hence
\(H(X_{j^{-1}(S)}\mid Y_S,S,A)=O(\mathcal E_*)\). This bound
averages over \(A\). For the given joint law choose one \(A\)
attaining at most the average, before observing \(X,Y\). We now
have a deterministic \(j=j(X,Y)\) satisfying
\begin{equation}\label{eq:A5}
 H(X_{j^{-1}(S)}\mid Y_S,S)=O(\mathcal E_*)
\end{equation}
whenever \(S\) is uniform conditional on the data.

\emph{Adaptive sets.}
Let \(S_0\) depend arbitrarily on the arrays and auxiliary randomness.
Draw a fresh uniform \(S_1\) and put \(S_2=S_1\triangle S_0^c\),
where \(\triangle\) denotes symmetric difference.
For each fixed \(S_0\) the flip is a bijection. Thus each mask
separately is uniform conditional on the data, as required by
\eqref{eq:A5}. Their dependence makes them agree on \(S_0\) and
disagree everywhere else.

Put \(W=(S_0,S_1,S_2)\) and \(J=j^{-1}(S_0\cap S_1)\).
Given \(W,Y_{S_1}\), supply \(J,j^{-1}(S_1)\) and recover \(X_J\)
at total entropy cost \(O(\mathcal E_*)\). Since the masks agree
on \(S_0\), the same tuple can be recovered using \(S_2\).
Off \(S_0\) the sets \(S_1\setminus S_0,S_2\setminus S_0\)
partition \(S_0^c\), so
\[
 I(Y_{S_1}:Y_{S_2}\mid Y_{S_0},W)\le d_Y+3N.
\]
Indeed \(H(Y\mid W)\ge Nb-d_Y-3N\), and giving \(Y_{S_0}\)
costs at most \(b\mathbb E|S_0|\). The two remaining parts
together have width \(b\mathbb E|S_0^c|\) on average.
Apply \eqref{eq:A4} to \((J,X_J)\) with predictors \(Y_{S_1},Y_{S_2}\),
conditioning on \(Y_{S_0},W\). Repeating with \(S_1^c,S_2^c\)
covers the rest of \(j^{-1}(S_0)\). Combining the tuples using
their index sets and dropping the fresh masks, which cost at most
\(2N\) bits, yields
\[
 H(X_{j^{-1}(S_0)}\mid Y_{S_0},S_0)=O(\mathcal E_*).
\]

\emph{Repairing collisions.}
Now we may take \(S_0\) to be the image of \(j\). Its preimage is
all of \([N]\), so \(Nb-d_X\le N+b\mathbb E|S_0|+O(\mathcal E_*)\).
Thus the expected number of missing targets is \(O(\mathcal E_*/b)\).
Keep one preimage of each occupied target and move the surplus to
the missing targets in deterministic order. This defines \(\pi\).

For any \(S_0\), supply the old and new preimage sets and the
symbols in \(\pi^{-1}(S_0)\setminus j^{-1}(S_0)\). Only moved
indices can occur in the difference, so this costs \(O(\mathcal E_*)\)
in expectation. This proves the forward bound in \eqref{eq:A1}.
The reverse bound follows by the chain rule since
\[
 H(X_{T_0}\mid T_0,S_0)\ge b\mathbb E|T_0|-d_X-2N,\qquad
 H(Y_{S_0}\mid T_0,S_0)\le b\mathbb E|T_0|.
\]
\end{proof}

\section{Entropy of the differences}\label{app:pivots}

We bound the entropy lost in a comparison by recovering the erased
symbols from the retained differences. Each difference lets us
pass from one end of an arrow to the other. To pass between the
two ports of a vertex we use the matching from \eqref{eq:8}.
We must charge only a small fraction of its error and avoid
specifying the matching itself.

Let \(X,Y\) be arrays of \(N\) symbols in \(\mathbb F_2^b\) and
\(\pi=\pi(X,Y)\) the matching before type repair. We use only that
for every random \(T\subseteq[N]\) and \(S=\pi(T)\),
\begin{equation}\label{eq:B1}
 \max\{H(X_T\mid Y_S,T,S), H(Y_S\mid X_T,T,S)\}\le\eta Nb .
\end{equation}
The sets may depend on both arrays and auxiliary randomness.
Each tuple is in its own index order. In this appendix we show
all conditioning explicitly, including any conditioning on flags.

At vertex \(v\) the two ports carry \(X_v,Y_{\pi(v)}\).
After type deletion their observation widths in units of \(b\) bits
are \(\alpha_v\in\{0,1/2,1\}\) and \(\beta_v\in\{0,1\}\).
Width \(1/2\) gives a balanced hash with \(2^{b/2}\) preimages
per value. We may measure a retained quantum output to obtain
an observation, provided the joint law agrees with that of the
corresponding functions of \(X,Y\).

Independently at each physical port choose its width and at most
one nomination. Only an explicit full symbol can nominate.
Each port has at most \(\Delta_0\) possible nominations, each
of unconditional probability at most \(q\). Width one has
probability at least \(\kappa>0\). Assume \(\Delta_0q\le\kappa/2\)
and put \(z=q^2\). The choices and the independently sampled
hash tables \(\mathcal H\) are independent of \(X,Y,\pi\).
Implicit constants below depend only on \(\Delta_0\).

Represent every mutual nomination of \(X_i,Y_j\), including an
equality check, by an edge \(i\to\pi^{-1}(j)\). Let \(\mathcal D\)
be the graph on the vertices incident to these edges. Each vertex
has in-degree and out-degree at most one. Erase the tuple \(V\)
of all symbols used by the edges, keeping the differences
\(X_i-Y_j\) on ordinary arrows in a tuple \(W\).
Write \(O\) for the other observations and \(\alpha',\beta'\)
for their widths, zero at erased ports.

Remove the check edges from \(\mathcal D\), keeping all its
vertices. In the resulting graph \(\mathcal D'\), let \(C'_{\rm cyc}\)
count cycles, including loops. For each path \(P\) write
\(s(P),e(P)\) for its start and end. Include isolated vertices
as paths of length zero. Put
\[
 L=C'_{\rm cyc}+\sum_P(1-\beta'_{s(P)})(1-\alpha'_{e(P)}).
\]

\begin{lemma}\label{lem:pivots}
The mean entropy loss \(\mathcal L_{\rm cmp}\) on replacing \(V\)
by \(W\), before adding fresh bits, satisfies
\begin{equation}\label{eq:B2}
 \mathcal L_{\rm cmp}
 \le b\,\mathbb E L+O\bigl(N+(z/\kappa^2)\eta Nb+z^4Nb\bigr).
\end{equation}
For a fixed matching, independent uniform \(X_i\) and
\(Y_{\pi(i)}=X_i\), the loss with only the stated classical
observations is exactly \(b\,\mathbb E L\).
\end{lemma}

\begin{proof}
For copies, each vertex of \(\mathcal D\) had at least one full
observation. The differences determine the symbols in each
component of \(\mathcal D'\) up to one uniform shift. A cycle
leaves all \(b\) bits of the shift free. On a path, a full
observation at the start fixes the shift. In its absence the
observation at the end removes exactly its width by balancedness.
This proves the equality, including for isolated vertices.

For general inputs let \(R\) contain the unchanged systems
and all flags. Since \(W\) is a function of \(V\) and the
flags, the loss is \(H(V\mid W,R)\). Extract \(O\) from \(R\)
and keep just the hash tables and a record \(F\) of widths
and nominations in physical port order. Data processing gives
\[
 \mathcal L_{\rm cmp}\le H(V\mid W,O,F,\mathcal H).
\]
In particular \(F\) identifies the two physical ports of each
difference. We will bound this conditional entropy by giving
enough information to recover \(V\).

\emph{Recovery along a path.}
First supply all erased symbols in components of \(\mathcal D\)
with at least four edges. A component of \(j\ge4\) edges contains
at least \(j/4\) runs of four successive distinct edges. Given
the arrays, there are at most \(N\Delta_0^4\) possible runs, each
requiring eight independent nominations. This costs \(O(z^4Nb)\)
bits on average.

In each remaining component remove the checks as above. On a path
with \(\beta'_{s(P)}=1\), start with the observed second symbol.
Predict the first symbol at that vertex from the second, then
use the difference to recover the second symbol at the next
vertex. Continue forward. If \(\beta'_{s(P)}=0\), supply the
first symbol at the end for \(b(1-\alpha'_{e(P)})\) bits,
completing its hash if needed. Now predict second symbols from
first symbols and follow the arrows backward. At the last vertex
visited, make the prediction only if its target was erased.
This rule also covers a path of length zero. On a cycle supply
one second symbol for \(b\) bits and proceed forward.
Thus the starting symbols cost at most \(bL\) bits before
charging for predictions.

Schedule each remaining component of \(\mathcal D\) separately.
Order its paths after check removal by their least vertices and
start any cycle at its least vertex. Assign the \(r\)th prediction
to round \(r\). With at most four vertices and one prediction per
vertex, four rounds suffice. Each round uses at most one vertex
per component of the original \(\mathcal D\).

\emph{Charging only for the predicted symbols.}
Group predictions by round and direction, giving eight classes.
Enlarge each class by adding, with independent fair coins,
vertices outside \(\mathcal D\) with two full observations.
Give the two index sets of each enlarged class in physical
port order. Separately mark the actual predictions on both
sides, the starting symbols and the symbols supplied in full
for large components. There are a fixed number of lists of length \(N\), so
their total cost is \(O(N)\) bits.

Before the first round and after each round, use \(W,F\) to recover
the other end of every difference with one known end. This supplies
the sources for each prediction and recovers any remaining endpoints.
Both symbols of each added vertex are already known.
Since each tuple in \eqref{eq:B1} is in physical order, the two
index sets suffice without \(\pi\).

Consider a class predicting \(X\) from \(Y\). Let \(J\) be its
enlarged first index set, \(J'=\pi(J)\) its second, and
\(I\subseteq J\) its actual targets. For \(i\in J\) define
the log loss on the realized symbol by
\[
 \ell_i=-\log\Pr(X_i\mid J,J',Y_{J'},X_{J\cap[1,i)}).
\]
The predictor ignores the marks and all other classes. By \eqref{eq:B1},
\[
 \mathbb E\sum_{i\in J}\ell_i=H(X_J\mid J,J',Y_{J'})\le\eta Nb .
\]
Let \(G\) record everything known to the decoder, including the
marks. It determines \(I,J,J',Y_{J'}\) and \(X_{J\setminus I}\).
In index order each predecessor is known when needed, so the
product of the displayed probabilities over \(i\in I\) defines a
predictive law for \(X_I\) given \(G\). On null prefixes use any
law. Nonnegativity of relative entropy gives
\(H(X_I\mid G)\le\mathbb E\sum_{i\in I}\ell_i\).

To estimate this sum, leave the marks out of the conditioning.
We claim that for \(i\in J\),
\begin{equation}\label{eq:B3}
 \Pr(i\in I\mid X,Y,\pi,J,J')=O(z/\kappa^2).
\end{equation}
Condition on \(X,Y,\pi\) alone and prescribe values of \(J,J'\).
Consider a possible component of \(\mathcal D\) through \(i\) with
\(1\le j\le3\) edges. Condition further on all port choices and
auxiliary coins outside its vertices. For this component to
occur with \(i\) an actual target requires
\(2j\) specified nominations, of joint probability at most \(z^j\).
Its only member of the class is then \(i\).

Whenever this event is possible, we can instead include \(i\)
as an added vertex. Require both its ports to have full width
without nominating, each with probability at least
\(\kappa-\Delta_0q\ge\kappa/2\). Require no nomination at the
other ports of the component, each with probability at least
\(1/2\). Set the auxiliary coins for this class to include only
\(i\) among these vertices. With at most six other ports and
four coins this alternative has probability at least
\(2^{-12}\kappa^2\). No executed edge crossed the boundary, and
removing nominations creates none. Thus all outside schedules
are unchanged. The mark at \(i\) changes but \(J,J'\) do not.

For each outside choice the probability of the given sets with
this component and prediction is at most \(2^{12}z^j/\kappa^2\)
times the probability of the sets alone. Average over outside
choices and sum over the \(O_{\Delta_0}(1)\) possible paths or
cycles of at most three edges through \(i\). This proves \eqref{eq:B3}.

Given \(X,Y,\pi,J,J'\), all the \(\ell_i\) are fixed and
nonnegative. Hence
\[
 \mathbb E\sum_{i\in I}\ell_i
 \le O(z/\kappa^2)\,\mathbb E\sum_{i\in J}\ell_i
 \le O\bigl((z/\kappa^2)\eta Nb\bigr).
\]
For the reverse direction exchange the arrays and use the
other inequality in \eqref{eq:B1}. By the chain rule, the cost
of the lists, the large components and the starting symbols,
followed by the eight classes in round order, bounds
\(H(V\mid W,O,F,\mathcal H)\). This proves \eqref{eq:B2}.
\end{proof}

For arrows alone, the exterior widths on each path are unchanged,
so the mean of \(L\) over the flags at fixed \(\pi\) is \(F(\pi)\)
in \eqref{eq:10}. This gives \eqref{eq:11} since \(z/\kappa^2=4p^8\),
\(\eta Nb=O(\Xi/p^2)\) and \(bz^4=2\).

\section{Why randomize the auxiliary input?}\label{sec:example}

Set \(b=2\). Let \(V\) prepare the Bell state
\((|00\rangle+|11\rangle)/\sqrt2\) on \(E B_1\) and send one
input qubit unchanged to \(B_2\), with \(B=B_1B_2\). Then
\(h_n(\mathcal N)=1\) since \(E\) is always maximally mixed.
For odd \(m\ge3\) let \(\mathcal D_m\) use the sharing map
and uniform omission of Sec.~\ref{sec:shares} with \(U=I\).
We show that
\[
 P(\mathcal D_m)=2(m-2),\qquad Q(\mathcal D_m)\le 2(m-2)-1+2/m .
\]

\emph{A private ensemble.}
Label the two qubits of share \(i\) by \(i1,i2\) and use subscripts
to specify where Paulis act. The sharing map sends the Bell
constraints to \(X_E\prod_i X_{i1}\) and \(Z_E\prod_i Z_{i1}\).
Their joint \(+1\) eigenspace is the range before routing.

Put \(A_i=X_{i1}X_{i2}\) and \(B'_i=Z_{i1}Z_{i2}\). A message
specifies the signs of \(A_1A_i,B'_1B'_i\) for \(2\le i\le m\).
The \(2m\) constraints commute and are independent. In a product
equal to the identity, the action on \(E\) rules out both global
constraints, and the second qubits of shares \(2,\ldots,m\) rule
out the others. Each sector thus has dimension two. Choose the
signs uniformly and use the normalized sector projector as the
signal before routing. Since each sector lies in the range, the
sender can prepare its preimage.

In the Pauli expansion the sign constraints generate all even
products of the \(A_i\)'s and independently of the \(B'_i\)'s.
A partial trace keeps only terms supported on the remaining qubits.
For the environment to retain a term, the second qubit of each
unomitted share must be untouched. This excludes both local factors
there and, by parity, on the omitted share as well. Neither global
constraint nor their product survives alone. The environment thus
sees only the identity term for every message and omission.

On the receiver's \(m-1\) shares each family has \(m-2\)
independent generators. The reduced signal is maximally mixed
on their common signed eigenspace of dimension \(2^{2(m-1)-2(m-2)}=4\).
Averaging over signs and tracing out \(E\) leaves only the identity.
The receiver therefore gains \(2(m-1)-2\) bits, giving
\(P\ge p_1\ge2(m-2)\).

\emph{Private upper bound.}
Put \(R=E^n\). For each omission string \((j_1,\ldots,j_n)\)
let \(G_t\) collect share \(j_i+t\) modulo \(m\) at each use \(i\),
for \(0\le t<m\). Let \(G_{\ne t}\) collect all the other shares.
For every state,
\[
 0\le \sum_t[S(G_{\ne t})-S(G_t)]\le m(m-2)nb .
\]
For \(t\ne u\) let \(A\) collect all groups except \(G_t,G_u\).
Weak monotonicity \(S(A\mid G_t)+S(A\mid G_u)\ge0\) gives
\(S(G_{\ne t})+S(G_{\ne u})\ge S(G_t)+S(G_u)\). Summing over
pairs gives the lower bound. For the upper bound use subadditivity
on each \(G_{\ne t}\). Each \(S(G_t)\)
then occurs with net coefficient \(m-2\) and is at most \(nb\).

Discarding \(R\) from the environment can only increase the private
difference. For each omission, evaluate \(S(G_{\ne0})-S(G_0)\) on
the mean state and subtract its average over the signals. Each
cyclic shift permutes the uniform omission strings. We can thus
average over \(t\), using the upper bound on the mean state and
the lower bound on every signal. Dividing by \(mn\) gives
\(p_n\le(m-2)b\).

\emph{Quantum upper bound.}
Keep \(R\) in the environment. Weak monotonicity for \(R\)
conditioned on \(G_0\) and \(G_{\ne0}\), followed by subadditivity
of the other groups conditional on \(R\), gives
\[
 S(G_{\ne0})-S(RG_0)
 \le S(RG_{\ne0})-S(G_0)
 \le \sum_{t\ne0}S(RG_t)-(m-2)S(R)-S(G_0).
\]
Add \(S(G_{\ne t})-S(RG_t)\) for every \(t\ne0\). The terms
\(S(RG_t)\) cancel on the right, and subadditivity bounds the
remaining expression by \((m-2)(\sum_t S(G_t)-S(R))\).
The left side now sums the coherent information over all shifts.
Since \(S(R)=n\) and \(S(G_t)\le nb\), averaging over the omissions
and dividing by \(mn\) gives the claimed bound for every blocklength.

\renewcommand{\bibsection}{
\end{document}